\documentclass[12pt]{article}
\usepackage{amsmath,amssymb,amsfonts,mathtools}
\usepackage[letterpaper,top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm}
\usepackage{tikz-cd}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={A Syntax for Higher Geometric Theories},
  pdfauthor={Zhenyu Sun}}
\allowdisplaybreaks[1]

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\U}{\mathcal U}
\newcommand{\V}{\mathcal V}
\newcommand{\Spc}{\mathcal S}
\newcommand{\Raw}{\mathsf{Arr}}
\newcommand{\sS}{\mathbf{sS}}
\newcommand{\sSet}{\mathbf{sSet}}
\newcommand{\B}{\mathcal B}
\newcommand{\A}{\mathcal A}
\newcommand{\J}{\mathcal J}
\newcommand{\M}{\mathcal M}
\newcommand{\K}{\mathcal K}
\newcommand{\R}{\mathcal R}
\newcommand{\UU}{\mathsf U}
\newcommand{\op}{\mathrm{op}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\geo}{\mathrm{geo}}
\newcommand{\lex}{\mathrm{lex}}
\newcommand{\oo}{\infty}
\newcommand{\prsh}{\mathcal P}
\newcommand{\hP}{\prsh_{\U}}
\newcommand{\vP}{\prsh_{\V}}
\newcommand{\simeqar}{\xrightarrow{\ \sim\ }}
\newcommand{\into}{\hookrightarrow}
\newcommand{\hh}[2]{\langle #1,#2\rangle}
\newcommand{\un}[1]{\underline{#1}}
\newcommand{\tri}{\triangleright}
\newcommand{\hsh}[1]{\mathsf h(#1)}
\newcommand{\cmark}[1]{\mathsf m_{#1}}
\newcommand{\bo}{\boxtimes}
\newcommand{\ra}{\longrightarrow}
\newcommand{\cell}[1]{\mathsf{#1}}
\newcommand{\nerve}{N_{\mathrm{R}}}
\newcommand{\fillop}{\mathsf{fill}}
\DeclareMathOperator{\Map}{Map}
\DeclareMathOperator{\Fun}{Fun}
\DeclareMathOperator{\Mod}{Mod}
\DeclareMathOperator{\Cart}{Cart}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\Syn}{Syn}
\DeclareMathOperator{\Sec}{Sec}
\DeclareMathOperator{\Tm}{Tm}
\DeclareMathOperator{\cosk}{cosk}
\DeclareMathOperator*{\colim}{colim}

\title{A Syntax for Higher Geometric Theories}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle

\begin{abstract}
A section over a homotopy pushout restricts to two sections and a
path on the overlap. We ask which data an extension can return
exactly. We give two constructions. In the first, a rule acts on
a bisimplicial set of inputs. A single operation respects arrows of
models and homotopies. Attaching outputs along previously assigned
faces gives a free term monad with strict substitution. Restriction
to generators is a trivial Reedy fibration in every logos. The
syntactic categories exhaust the logoi, with the Grothendieck
logoi corresponding to small presentations. Dependent extension
preserves the specified local triangles, also relative to a parameter
boundary. In the second construction we realize the slices in a
split model. For each external small simplicial set, colimit formation,
dependent extension and gluing of coherent cartesian families commute
strictly with change of context. The extension agrees with the given
map on the whole weight of the chosen cocone.
\end{abstract}

\setcounter{tocdepth}{1}
\hypersetup{bookmarksdepth=2}
\tableofcontents
\newpage

\section{Two substitutions}\label{sec:intro}

Let $W=B\amalg_A C$ be a homotopy pushout in spaces. A family $p$
over $W$ has a space of sections
\[
 \Sec_W(p)\simeq
 \Sec_B(p|_B)\times_{\Sec_A(p|_A)}\Sec_C(p|_C).
\]
The pullback remembers a path on $A$. There is a useful way to
retain more data. Specify a section on $A$ and a path from it to
each of the two restrictions. Composing one path with the inverse
of the other recovers the usual description. The composition can
identify distinct inputs. Which of them should we recover on
restricting an extension?

We ask to recover the input itself. There are two further tests.
If the input varies along an arrow of models, the chosen output
should restrict at each end to the output for that end. If we have
already made other choices at the two ends, we would like a relative
rule that respects those choices instead. Contractibility of the
space of extensions for each input alone gives neither prescription.

Two substitutions enter the answer. Substituting expressions for
generators acts on the entire array of inputs to a rule. Changing
context pulls a family back to a new base. We implement the first
by a free algebra and the second by choosing representatives for
the slices. In the calculus we retain the section together with its
coherent comparisons. In the split model we choose the representative
of the colimit as part of the construction. Section~\ref{sec:end}
shows why a bare section over an arbitrary representative of $W$
can lose information.

Fix strongly inaccessible cardinals $\kappa<\lambda$, put
$\U=V_\kappa$ and $\V=V_\lambda$, and use an auxiliary universe for
categories of all $\V$-small structures. Small means of size
$<\kappa$, up to recoding in $\U$. Raw expressions are sets in
$\V$. All indexing shapes in the geometric rules are external small
simplicial sets. For diagrams in an $(\oo,1)$-category,
a shape $K$ denotes the category it presents. We keep $K$ itself
for the syntax. Arrays
and their algebras form ordinary categories with the enrichments
specified below. A \emph{logos} is a
$\V$-small category with finite limits and small colimits such that for
every small diagram $X:K\to E$ with colimit $W$, base change induces
\begin{equation}\label{eq:vk}
 E_{/W}\simeqar\lim_{k\in K^\op} E_{/X_k}.
\end{equation}
Morphisms preserve finite limits and small colimits. We retain all
natural transformations between them. A logos presentable relative
to $\U$ is called a Grothendieck logos. Our orientation of geometric
arrows is that of inverse images.

A presentation $P$ consists of a bisimplicial set of generators with
specified cones and cocones. A model in $E$ sends these diagrams to
limits and colimits. Write $\Mod_P(E)$ for the category of models
with all natural transformations, and $\Fun_{\geo}$ for the full
subcategory of functors preserving the indicated structure.

\begin{theorem}[Syntax and interpretation]\label{thm:intro}
There is an explicit list of rules on marked bisimplicial arrays and
a free term monad $T$ for these rules. The underlying bisimplicial set of $TP$
presents a logos $\Syn(P)$. For any logos $E$ one has a natural
equivalence of categories
\begin{equation}\label{eq:main}
 \Fun_{\geo}(\Syn(P),E)\simeq\Mod_P(E).
\end{equation}
Let $\hh{P}{Z}$ denote the bisimplicial set of assignments to $P$
in a marked array $Z$. In the complete Segal space models of Section~\ref{sec:recognition},
restriction along $P\to TP$ is a trivial Reedy fibration. The
bisimplicial set $\hh{P}{TQ}$ of interpretations from $P$ to $Q$
has strictly associative and unital substitution. It presents
geometric functors $\Syn(P)\to\Syn(Q)$ with all natural
transformations. Every logos occurs up to equivalence, and the
logoi admitting a small presentation are precisely the Grothendieck
logoi.
\end{theorem}

\begin{theorem}[Dependent rules and splitting]\label{thm:second}
Homotopy colimits in the calculus admit elimination relative to a
specified boundary, including higher parameter boundaries. The rule
for gluing families inverts restriction up to equivalence. The slice
theory of any syntactic logos has a replacement with strictly functorial
reindexing preserving the rule operations exactly. In a separate
split comprehension model, homotopy colimits of any small external
shape admit formation, introduction and dependent extension strictly
stable under change of context. The same stability holds for gluing
along a specified coherent cartesian transformation. Computation
is an equality of maps on the entire coherent constructor in the
ambient slice.
\end{theorem}

The indexed replacement and the split model are compared through
their slices and section spaces. Comprehension in the former is
representable up to equivalence. Strict pairing in the latter does
not identify the two sets of raw operations.

The distinction between two extension properties governs the proof.
With chosen rule operations in the target, every assignment extends
uniquely by interpreting the constructors
(Theorem~\ref{thm:subst}). With only the geometric structure in the
target, the space of extensions is contractible, even relative to a
parameter boundary (Theorem~\ref{thm:initial}). The second property
allows us to derive additional operations inside the original term
monad. We apply it to families in Section~\ref{sec:dependent}.
Sections~\ref{sec:indexed} and~\ref{sec:split} deal respectively
with reindexing and comprehension.

\paragraph{Relation to earlier work.}
Anel's question on logos theory \cite{Anel} asks for a common treatment
of finite limits, small colimits and geometric structure. Part~I
\cite[Sections 2--4]{HTL} gives limit sketches and classifiers for these
structures. Its certificate sorts and prism tests are the starting
point of Section~\ref{sec:grammar}. Di Liberti and Meadows
\cite[Theorems 7.14 and 7.17]{DM} relate geometric sketches to
classifying topoi.

The closest comparison is Maruyama's boundary syntax
\cite[Section 5.2, (41)--(45), Propositions 32--33 and Theorem 34]{Mar}.
It already has marked formation and comparison rules, both directions
of descent, and initiality with all natural transformations.
His dependent calculus treats symbolic substitution, gluing, relative
parameters, naming and proof spaces
\cite[Lemmas 5, 24 and 27, Theorems 16, 25, 38 and 41]{Mar}.
In particular, the join construction in
\cite[Appendix A.5, Proposition 64]{Mar} retains the local section
triangles even with an extension prescribed on a subshape.

Here the datum assigned to one rule is a \emph{single section of
bisimplicial sets}. This requires every chosen output to agree with
the choices on all its faces in both directions. The free construction
enforces those equations while keeping separate operations for
prescribed boundaries. It gives a strict enriched substitution law
and an exact arity bound. We use algebraic fibrant replacement
\cite[Section 2]{Nik} and the enriched small object argument
\cite[Section 6]{BR}. For completion of enriched sketches by the
small object argument, including mixed limit and colimit sketches,
see Osser \cite[Theorems 3.20 and 4.4]{Os}.

For the second substitution, Lumsdaine and Warren's local universes
\cite{LW} separate a family from its name. Lumsdaine and Shulman
prove weak stability for pushouts and obtain strict stability in
the split model \cite[Theorems 4.2, 6.6 and 6.7]{LS}. We use the
coherent cone weight of Riehl and Verity \cite{RV} for an arbitrary
external shape. Two steps matter here. The map from the weighted
colimit to its fibrant replacement stays a trivial cofibration under
every parameter substitution. A family given by a coherent prism can
then be glued with that very prism as its restriction. The choices
take place over parameter objects, which may be nonfibrant.

\section{A grammar of marked arrays}\label{sec:grammar}

A diagram has cells in two simplicial directions. A certificate singles out a cone or
cocone. A rule extends these data along an inclusion, with any
prescribed part of the output held fixed.

\subsection{Sorts and boundaries}

Write $\sS=\sSet^{\Delta^\op}$ for the category of bisimplicial sets in $\V$. We write $K\bo D$
for the bisimplicial set with $(p,q)$-cells $K_p\times D_q$.
A horizontal shape $K$ gives the vertically discrete bisimplicial set $\hsh K$.
Let $R_{p,q}=\Delta^p\bo\Delta^q$ be the external product of
representables. Its boundary is the union of the horizontal and vertical
boundaries. A horizontal $1$-simplex will denote an arrow, a vertical
$1$-simplex a homotopy. A square with two horizontal directions uses
$\hsh{\Delta^1\times\Delta^1}$.

Our tests $a$ are the empty limit, the limit of a cospan,
and the colimit of each small simplicial set, with a fixed set of shape
representatives. Write $K_a$ for the input and $B_a$ for
$K_a^{\triangleleft}$ or $K_a^{\triangleright}$, respectively. There
are sorts
\[
 X_{p,q}\quad(p,q\geq0),\qquad M_{a,q}\quad(q\geq0).
\]
The $X_{p,q}$ have both sets of simplicial operators and the $M_{a,q}$ only
the vertical ones. A certificate $m\in M_{a,q}$ has an underlying $B_a$-diagram
of vertical degree $q$. Write $M_{a,q}X=(M_a X)_q$.
A raw array $X$ consists of its underlying
$\un X\in\sS$ and maps of simplicial sets
\[
 M_a X\ra \un X[B_a],\qquad
 \un X[B]_q=\operatorname{Hom}_{\sS}(B\bo\Delta^q,\un X).
\]
Distinct certificates can have the same underlying diagram. An array map
commutes with the operators and with taking the underlying diagram.

For a presheaf description, form the category $\J$ obtained from $\Delta$ by adding
one object $m_a$ for each test and arrows $[p]\to m_a$ indexed by
$(B_a)_p$, with precomposition by simplicial operators. There are no
other new nonidentity arrows. Then
$\Raw=\sSet_{\V}^{\J^\op}$. We also write $\hsh K$ for its extension with
no certificates. Let $b_j$ be the discrete representable at $j$.
The representable $\cmark a=b_{m_a}$ has diagram $B_a$ and a single
generating certificate. Write
\[
 \partial b_{[p]}=\hsh{\partial\Delta^p},\qquad
 \partial b_{m_a}=\hsh{B_a}.
\]
To mark a given diagram $B_a\to D$ one attaches $\cmark a$ to
$\hsh D$ along $\partial b_{m_a}$. Attach distinct slots for repeated
requirements. A presentation is an arbitrary raw array. Generators and relations
may occur in either simplicial direction.

The size of $P$ is the cardinality of the disjoint union of the
$P_{p,q}$ and the $M_{a,q}P$. In particular a small presentation
may use only a small set of nonempty certificate sorts. The index
category $\J$ itself can have $\kappa$ objects. Each representable
is small, since a fixed $B_a$ is small. Closing fewer than $\kappa$
cells under all operators still gives fewer than $\kappa$ cells.
This convention also applies to a small subarray of a large array.

\subsection{Judgments}

The functor $\pi:\J\to\Delta$ is the identity on $\Delta$ and sends
each new object to $[0]$. For $L\in\sS$ put
\[
 X\odot L=X\times\pi^*L,\qquad
 \hh{A}{X}_{p,q}=\operatorname{Hom}_{\Raw}(A\odot R_{p,q},X).
\]
Since $\pi(m_a)=[0]$, the certificate sort of $A\odot L$ is
$M_a A\times L_{0,\bullet}$. In the diagram
of a pair $(m,\ell)$ the $A$-component is the diagram of $m$,
while the $L$-component is horizontally constant at $\ell$. Thus along an
arrow of models we require a certificate at each end. The arrow
between the two diagrams can be noninvertible.

The action preserves colimits separately, and
$(A\odot L)\odot N\cong A\odot(L\times N)$. Density of the
$R_{p,q}$ and cartesian closure of the presheaf category give
\[
 \operatorname{Hom}_{\sS}(L,\hh{A}{X})\cong
 \operatorname{Hom}_{\Raw}(A\odot L,X)\cong
 \operatorname{Hom}_{\Raw}(A,X^L),
\]
where $X^L$ denotes the cotensor.

A rule is an inclusion $r:A_r\into B_r$ of raw arrays. Its formal
operation and equations, in any bidegree, are
\begin{equation}\label{eq:judgment}
 \frac{P\vdash u:A_r[p,q]}{P\vdash\fillop_r(u):B_r[p,q]},
 \qquad
 r^*\fillop_r(u)=u,\qquad
 \alpha^*\fillop_r(u)=\fillop_r(\alpha^*u).
\end{equation}
Here $u$ is a compatible array of expressions on $A_r\odot R_{p,q}$,
and $\alpha$ is a pair of simplicial operators. The first equation
fixes the input. The second specifies every face and degeneracy of
the output. For example, let $u$ have bidegree $(1,1)$. Taking the
horizontal source and then the vertical target gives
\[
 d^v_0d^h_1\fillop_r(u)
   =\fillop_r(d^h_1d^v_0u).
\]
Thus the value at this corner has already been chosen by the same
operation on vertices. A different prescribed corner will require
a relative instance of the rule. In Section~\ref{sec:terms} we construct the expressions
and their equality together. In particular an equivalence of
objects alone gives no conversion between expressions.

\subsection{The rule list}\label{sec:list}

For $r:A\into B$ and $v:L\into N$ write
\[
 r\,\square\,v:
 (B\odot L)\amalg_{A\odot L}(A\odot N)\into B\odot N .
\]
For a vertical simplicial set $D$ write $vD=\Delta^0\bo D$.
Throughout the list, an unmarked horizontal shape denotes its
image under $\mathsf h$.

\paragraph{Fibrancy and composition.}
Take
\[
 (\partial b_j\to b_j)\,\square\,
       (v\Lambda_i^n\to v\Delta^n),\qquad
 \operatorname{Sp}[n]\into\Delta^n,\qquad
 \Delta^0\into N\mathcal I .
\]
The horn inclusions range over all $j\in\J$, $n\geq1$ and $0\leq i\leq n$. The
spine inclusions have $n\geq2$
and use the successive edges. The last map picks one object of the walking
isomorphism $\mathcal I$. At $j=m_a$ the horn inclusions govern lifting of
certificates
over a prescribed diagram.

\paragraph{Formation and introduction.}
For each test use
\begin{equation}\label{eq:form}
                    K_a\into\cmark a .
\end{equation}
The new vertex, the cone edges, all mixed simplices and the certificate
are outputs of the same rule. We denote the colimit instance by
$\cell{HC}_K$, the other two by $\cell{One}$ and $\cell{PB}$.

\paragraph{Comparison.}
Put $K=K_a$, $B=B_a$ and
\[
 D=(\Delta^1\times B)\amalg_{\Delta^1\times K}K .
\]
For a limit, mark the end $e=1$. For a colimit, mark $e=0$.
Use the inclusion
\begin{equation}\label{eq:cmp}
 B_{1-e}\amalg_K\cmark a\into D\amalg_{B_e}\cmark a .
\end{equation}
The projection used in forming $D$ fixes the diagram on $K$.
The two ends meet in exactly $K$. For a colimit the rule gives
a comparison from the marked cocone to an arbitrary cocone, with the
identity transformation on its base.

\paragraph{Descent and stability.}
Start with the prism
$\Delta^1\times K^\tri$, written $Y\to X$. Mark the target colimit
and the pullback squares on the edges of $K$. Denote the resulting
array $D_K$. Add the source colimit mark to get $D_K^c$ and the
remaining pullback marks at the cone edges to get $D_K^p$.
Here a square is the cone on its cospan, using the isomorphism
between the cone on the walking cospan and $\Delta^1\times\Delta^1$.
Use one slot for every edge in $K_1$, including degenerate edges
whose squares are automatically pullbacks. Two slots remain distinct
even when their restrictions agree. The additional slots correspond
to the edges from the vertices of $K$ to the apex.
Use both inclusions
\begin{equation}\label{eq:rulesdesc}
 D_K^c\into D_K^{cp},\qquad D_K^p\into D_K^{cp},
 \qquad D_K^{cp}=D_K^c\amalg_{D_K}D_K^p .
\end{equation}
These rules, denoted $\cell{Desc}$ and $\cell{Stab}$, add certificates
to diagrams already written down.

\paragraph{Cartesian extension.}
Given $X:K^\tri\to\un Z$ and an arrow $E\to X_*$ at the cone vertex,
extend them to a prism $Y\to X$ with all squares marked pullbacks.
The inclusion is from
\[
 (\{1\}\times K^\tri)\cup(\Delta^1\times\{*\})
 \quad\text{into}\quad \Delta^1\times K^\tri
\]
with the same pullback slots as in $D_K^p$ on the right. We call
the rule $\cell{Cart}_K$.
It makes no demand that $X$ be a colimit.

\paragraph{Dependent extension.}
For $L$ let $J(L)$ be the array obtained from $\Delta^2\times L$ by
collapsing $\Delta^{\{0,2\}}\times L$ to $L$ by projection. Its
$12$ edge gives a transformation $p:Y\to X$ over $L$. A full triangle
is a section with its comparison to the identity. Use
\begin{equation}\label{eq:dep}
 D_K^{cp}\amalg_{\Delta^{\{1,2\}}\times K}J(K)
 \ \into\
 D_K^{cp}\amalg_{\Delta^{\{1,2\}}\times K^\tri}J(K^\tri),
\end{equation}
identifying the $12$ direction with the prism direction.
We call this rule $\cell{Ind}_K$. The intersection of the smaller triangle
array with the full $12$ prism is its $12$ face on $K$, so the map
is monic. Its equation on $J(K)$ is the computation rule.

\paragraph{Relative instances.}
For every rule $r$ just listed include also
$r\square i$ for each small bisimplicial inclusion $i$. Choose a set
of representatives, including the boundary inclusions. A relative
instance is a separate operation with the indicated data fixed. It
need not agree with a choice made without the boundary. Iterated
instances use $(r\square i)\square j\cong r\square(i\square j)$,
with the inner product on the right taken in bisimplicial sets.
For isomorphic shapes we transport operations along fixed
identifications, with no equivariance requirement. Each domain
and codomain has fewer than $\kappa$ cells in all degrees and sorts
together. The resulting list $\R$ has size at most $\kappa$ in $\V$.

For instance, taking $i:\hsh{\partial\Delta^1}\into\hsh{\Delta^1}$
for the rule $\cell{Ind}_K$ prescribes both endpoint extensions
in the example of Section~\ref{sec:intro}. The absolute operation
would instead return its own outputs at the two endpoints. The
relative operation respects faces and degeneracies of any further
parameter, with the prescribed extensions now part of the input.
For this instance of $\cell{Ind}_K$ the input also includes the
prism certificates. Forming the expression requires no test for
universality in a model.

For a minimal example, present the terminal logos by the complete
Segal nerve of a groupoid with two distinct objects and a unique
arrow between each ordered pair. Mark all universal cones.
The operation $\cell{One}$ has a point as its parameter object of
inputs. Once it picks the first object, it must send the horizontal
identity to the degenerate edge there. In the separate instance
with parameter $\hsh{\Delta^1}$ and empty boundary one may choose
the arrow from the first object to the second. Both vertices are
valid terminal objects. The second choice could never be the value
of the first operation on a degenerate input. In both cases the
terminal certificates belong to the output.

\section{Terms and strict substitution}\label{sec:terms}

An $\R$-algebra is an array $X$ equipped, for every $r$, with a
bisimplicial section
\[
 s_r:\hh{A_r}{X}\ra\hh{B_r}{X}
 \quad\text{of}\quad r^*.
\]
An algebra map preserves each section. The construction in this
section works for any set of monic rules of the stipulated size,
independently of the particular geometric list.

This is the form of enriched operation in Lucyshyn-Wright and
Parker \cite[Definition 5.2 and Theorem 5.20]{LP}, with arity
$A_r$, parameter $B_r$ and equation $r^*s_r=\id$. We give the
free construction explicitly because we need to locate an old term
inside a new one. In particular, the naming argument in
Lemma~\ref{lem:name} uses the actual inclusions in the construction.

\subsection{The recursion}

Set $X_0=P$. At stage $\alpha$ form the parameter objects
\[
 H_r^\alpha=\hh{A_r}{X_\alpha},\qquad
 L_r^\alpha=\bigcup_{\beta<\alpha} H_r^\beta\subseteq H_r^\alpha .
\]
An input in $H_r^\alpha$ may be new even when both ends of an
arrow have already received outputs. The subobject $L_r^\alpha$
records all the parameters whose outputs we must keep. Attach the
others by a single pushout over the rules.
\begin{equation}\label{eq:attach}
\begin{tikzcd}[column sep=2.0em,row sep=1.5em]
 \displaystyle\coprod_r
 \bigl((B_r\odot L_r^\alpha)
 \amalg_{A_r\odot L_r^\alpha}(A_r\odot H_r^\alpha)\bigr)
 \arrow[r]\arrow[d,hook] & X_\alpha\arrow[d,hook]\\
 \displaystyle\coprod_r B_r\odot H_r^\alpha
 \arrow[r] & X_{\alpha+1}.
\end{tikzcd}
\end{equation}
The induction keeps, for each $r$, a map
$B_r\odot L_r^\alpha\to X_\alpha$ whose restriction on
$A_r\odot L_r^\alpha$ is evaluation. It is empty at stage zero.
Together with evaluation on $A_r\odot H_r^\alpha$ it gives the top
arrow. The left vertical map is the union of two subobjects of
$B_r\odot H_r^\alpha$ in each summand. Thus its pushout on the
right is monic, even if the top arrow identifies cells. In particular
the $H_r^\alpha$ increase by monomorphisms. The bottom arrow gives
the required map for $L_r^{\alpha+1}=H_r^\alpha$ and restricts to the
previous one after inclusion. At limits take unions of the arrays
and of the compatible recorded data. At such a stage $L_r^\alpha$
can be strictly smaller than $H_r^\alpha$, since a premise may use
cells from cofinally many earlier stages. Set $TP=X_\kappa$.

All objects of this recursion belong to $\V$. To see the bound,
choose an infinite $\nu<\lambda$ at least $\kappa$ and at least the
number of input cells, and put $\chi=2^\nu<\lambda$. A parameter
simplex is specified by fewer than $\kappa$ cell values. If
$|X_\alpha|\leq\chi$, the identity $\chi^\nu=\chi$ bounds their
number, even after summing over all rules and bidegrees. The same
bound holds for the pushout and the unions up to and including
$\kappa$. If $|P|\le\kappa$, one can use the sharper bound
$|TP|\le\kappa$ throughout, because $\kappa^{<\kappa}=\kappa$.

\begin{proposition}[Freeness]\label{prop:free}
The recursion gives a free $\R$-algebra $FP$ with underlying array
$TP$. Its unit $\eta_P:P\into TP$ is monic. Every small array of
terms occurs before stage $\kappa$ and uses fewer than $\kappa$ input
cells and rule instances.
\end{proposition}
\begin{proof}
A parameter simplex of $\hh{A_r}{TP}$ is a map from
$A_r\odot R_{p,q}$, a shape of size $<\kappa$. Regularity puts it
in a common stage before $\kappa$. The lower arrow of~\eqref{eq:attach}
supplies its output at the next stage, and every later stage
retains it. The maps out of $B_r\odot H_r^\alpha$
are exactly compatible arrays of outputs, so their union defines
$s_r$ in both simplicial directions.

Given $P\to Y$ with $Y$ an algebra, suppose $f_\alpha:X_\alpha\to Y$
has been defined and respects the recorded outputs. On the $r$th
summand take the transpose of
\[
 H_r^\alpha \xrightarrow{\hh{A_r}{f_\alpha}}
 \hh{A_r}{Y}\xrightarrow{s_r^Y}\hh{B_r}{Y}.
\]
It agrees on $A_r$ by the section equation and on the old parameters
by induction, even when the assignment identifies two different
inputs. The pushout gives $f_{\alpha+1}$ respecting the newly
recorded outputs. Every algebra map out of $FP$ extending the original
assignment is forced to have exactly these restrictions. Unions
give the maps at limits, so existence and uniqueness follow.
Functoriality in arbitrary maps of presentations now follows by
free extension along $P\to Q\to TQ$. A change of generators need
not preserve the stage at which a premise first appears.

For the support assertion, a cell first added at stage $\alpha+1$
lies over a parameter simplex in $H_r^\alpha$. Record the cells
of the premise $A_r\odot R_{p,q}$ and the outputs already assigned
on the part of $B_r\odot R_{p,q}$ over the inverse image of
$L_r^\alpha$. These are fewer than $\kappa$ cells in $X_\alpha$.
Induction on the stage of first appearance and regularity of
$\kappa$ give a small support, also for any small family of cells.
Lemma~\ref{lem:name} will refine the construction to retain whole
attachments.
\end{proof}

We take the cells of~\eqref{eq:attach} as terms. Equality in these pushouts is
conversion. This is a set-theoretic
infinitary syntax. No decision procedure for its equality is assumed.

\subsection{Parameters in the adjunction}

For algebras $X,Y$ let $\hh{X}{Y}_{\rm alg}$ be the subobject of
$\hh{\UU X}{\UU Y}$ of families commuting with every chosen operation.
Here $\UU$ forgets the operations. Explicitly, a parameter family
$h:\UU X\odot L\to\UU Y$ induces
$h_*:\hh{A}{\UU X}\times L\to\hh{A}{\UU Y}$ for each $A$. We require
\[
 h_*(s_r^X\times\id_L)=s_r^Y h_* .
\]
Composition of families uses the same parameter on both sides,
via $L\to L\times L$. These equalities are stable under composition.

\begin{theorem}[Substitution]\label{thm:subst}
Restriction gives an isomorphism of bisimplicial sets
\begin{equation}\label{eq:enradj}
       \hh{FP}{Y}_{\rm alg}\ \cong\ \hh{P}{\UU Y}.
\end{equation}
Consequently $T=\UU F$ is a bisimplicially enriched monad. Its
Kleisli category has the exact equations
\[
 (h\star g)\star f=h\star(g\star f),\qquad
 \eta_Q\star f=f=f\star\eta_P,\quad f:P\to TQ.
\]
They hold in each common parameter bidegree.
\end{theorem}
\begin{proof}
For every $L$ there is a natural isomorphism
$\hh{A}{(\UU Y)^L}\cong\hh{A}{\UU Y}^{L}$ by associativity of the action.
Exponentiating the sections gives a cotensor algebra $Y^L$.
Under this isomorphism the map induced by the transpose
$\widetilde h:\UU X\to(\UU Y)^L$ is the exponential transpose
of $h_*$. Thus $\widetilde h$ preserves the sections precisely when $h$
satisfies the family equation above. In particular
it tests the equation on every parameter simplex, including
restrictions of the family. Ordinary algebra maps $FP\to Y^L$ are
precisely the $L$-families on the left of~\eqref{eq:enradj}.
Proposition~\ref{prop:free} identifies
them with maps $P\odot L\to\UU Y$, naturally in $L$. This proves
\eqref{eq:enradj}. Write $g^\sharp$ for free extension. The product
$g\star f=g^\sharp f$ is defined using the diagonal on parameters.
For independent parameter objects first pull both families back to
their product. Then $g^\sharp f^\sharp$ is an algebra family extending
$g^\sharp f$, so it equals $(g\star f)^\sharp$ by uniqueness.
The identity family extends the unit. These identities prove the
equations, including their compatibility with all faces and
degeneracies. The enriched action of $T$ on a family $u:P\to Q$
is $(\eta_Q u)^\sharp$ on underlying arrays. Its multiplication is
the extension of $\id_{TP}$, and the same equations give enriched
naturality and the monad laws.
\end{proof}

\begin{remark}
The strict $T$-algebras are precisely the $\R$-algebras. Indeed,
from an action $a:TX\to X$ one recovers the sections as
$\hh{B_r}{a}s_r^{FX}\hh{A_r}{\eta_X}$. The equality
$a\,Ta=a\mu_X$, naturality of $\eta$, and preservation of sections by
$Ta$ and $\mu_X$ give
$s_r^X\hh{A_r}{a}=\hh{B_r}{a}s_r^{FX}$.
Thus $a$ is the unique extension of $\id_X$. Conversely a chosen
algebra recovers its own sections in this way. The same equation shows
that algebra morphisms coincide.
\end{remark}

\section{Recognition of the models}\label{sec:recognition}

A rule operation gives extensions in every bidegree.
We first recover the universal properties of the underlying diagrams
using only vertical parameters. We then let the diagrams vary along
arrows and recover the full category of models.

A map of simplicial spaces is a \emph{trivial Reedy fibration} if it lifts
against every monomorphism
of bisimplicial sets. Equivalently it is a Reedy fibration and a
weak equivalence at each horizontal level. Call $Z$ \emph{local} if
$\un Z$ is a Reedy fibrant complete Segal space presenting a logos
and, for each $a$, the certificate map factors as
\begin{equation}\label{eq:valid}
 M_aZ\xrightarrow{\ \sim\ } V_a\into\un Z[B_a],
\end{equation}
where $V_a$ is the union of the components of universal cones of
the indicated kind and the first map is a trivial Kan fibration.
The inclusion of a union of components is a Kan fibration, hence
so is the composite. Taking $M_aZ=V_a$ gives a local presentation
of every logos. We use the complete Segal space comparison
of Rezk \cite{Rezk} and Joyal--Tierney \cite[Theorem 4.11]{JT}, so
$\un Z[B]\simeq\Fun(B,E)^\simeq$ for the category $E$ presented by
$\un Z$. Put $\Map_v(A,Z)=\hh{A}{Z}_{0,\bullet}$.

\subsection{Tests on spaces of diagrams}

\begin{lemma}\label{lem:fib}
Lifting against the horn inclusions of Section~\ref{sec:list} is
equivalent to Reedy fibrancy of $\un Z$ and the requirement
that every $M_aZ\to\un Z[B_a]$ be a Kan fibration. Under these conditions, for
any monomorphism $i$
of arrays, $\Map_v(i,Z)$ is a Kan fibration. It is trivial if $i$ is
also an objectwise weak equivalence.
\end{lemma}
\begin{proof}
Adjunction identifies the first conditions with the matching
fibrations at the ordinary sorts and the displayed fibration at each
certificate sort. A lift against an objectwise trivial monomorphism
of arrays is obtained first on the underlying simplicial spaces by
Reedy fibrancy, since Reedy cofibrations here are monomorphisms.
Then lift independently at each certificate sort over the now specified
diagram using the fibration $M_aZ\to\un Z[B_a]$. Apply this observation to the pushout
product of $i$ with a vertical horn or, for trivial $i$, a vertical
boundary. These pushout products are objectwise trivial monomorphisms
by the simplicial set model structure.
\end{proof}

\begin{lemma}\label{lem:detect}
An array $Z$ is local exactly when every rule in the initial list,
before taking relative instances, induces a trivial Kan fibration
$\Map_v(B_r,Z)\to\Map_v(A_r,Z)$. In particular an algebra has local
underlying array.
\end{lemma}
\begin{proof}
For an algebra the vertex fillers for $r\square v(\partial\Delta^q
\to\Delta^q)$ give, by adjunction, lifts against every vertical
boundary for $\Map_v(r,Z)$. This includes $q=0$. Now suppose only
the stated vertical tests hold. Surjectivity on vertices for the
horn list implies the fibrancy conditions of Lemma~\ref{lem:fib}. The spine
and walking isomorphism conditions
say exactly that the resulting Segal space is complete. In the
opposite direction completeness gives equivalences for these tests
and the lemma makes them fibrations.

\emph{Formation and comparison.}
For a limit test, formation says that $M_aZ\to\un Z[K_a]$ is a
trivial Kan fibration. Its fiber at $d$ consists of cones on $d$
\emph{together with} certificates. To identify the cones themselves,
fix one such cone $\ell$ with its certificate and any cone $z$ on
$d$. The fiber of the comparison map \eqref{eq:cmp} is
\[
                   \Map_{\mathrm{Cone}(d)}(z,\ell).
\]
Indeed the cone category is presented by the fiber over $d$ of
restriction from the horizontal power by $B_a$ to the power by $K_a$.
This is a fibration of complete Segal spaces by the cartesian model
structure. Replacing $\Delta^0\star K_a$ over $K_a$ by the fat
join identifies the fiber with the fat slice. Its comparison with
the usual cone category is an equivalence by the duals of
\cite[Propositions 4.2.1.2 and 4.2.1.5]{HTT}, as in
\cite[Lemma 2.2]{HTL}. Collapsing the
prism on $K_a$ fixes the identity of $d$, and fixing the two ends
gives the indicated mapping space. These strict fibers compute
homotopy fibers by Lemma~\ref{lem:fib}. Thus comparison says exactly
that every certified cone is terminal.

Consider the union $V_a\subseteq\un Z[B_a]$ of universal components.
Its restriction to $\un Z[K_a]$ is a Kan fibration, since a horn
lift for the unrestricted map stays in the component of a prescribed
vertex. Its fibers are the spaces of terminal cones and are
contractible, with nonemptiness supplied by formation. In the
factorization $M_a Z\to V_a\to\un Z[K_a]$ the composite and the
second map are now trivial Kan fibrations. The first is a fibration
by Lemma~\ref{lem:fib} and a weak equivalence by two out of three.
Conversely, in a local array universal cones exist, so this same
factorization proves formation and the mapping space calculation
proves comparison. For colimits reverse the direction.
Terminal objects and pullbacks suffice both for existence and for
preservation of finite limits by the duals of
\cite[Corollaries 4.4.2.4 and 4.4.2.5]{HTT}.

\emph{Descent.}
In the two prism rules only certificates are added. Over a fixed
input their space is a product of contractible fibers if all the new
conditions hold, and empty otherwise. Conversely, every diagram
satisfying the input conditions admits certificates. Thus for a map
of cocones $\bar Y\to\bar X$, cartesian on $K$ and with $\bar X$
colimiting, the two tests together assert
\begin{equation}\label{eq:criterion}
 \text{the source cocone is colimiting}
 \quad\Longleftrightarrow\quad
 \text{all the cone squares are pullbacks}.
\end{equation}
Here cartesian means that all naturality squares are pullbacks.
For arbitrary $K$ we may fill inner horns to present its category.
This adds no vertices. Each new edge is a composite, and pullback
squares paste, so the original edge tests suffice. The same
replacement preserves diagram and cocone categories up to
equivalence.

Write $X=\bar X|_K$ and $W=\bar X_*$. Let $\Cart(X)$ be the full
subcategory of $\Fun(K,E)_{/X}$ on cartesian transformations.
By the prism criterion of Part~I \cite[Lemma 2.1]{HTL},
\eqref{eq:criterion} for all $K$ is equivalent to~\eqref{eq:vk}.
In this criterion $\Cart(X)$ computes the limit of the slices
by straightening the codomain fibration. The adjunction is
\[
 L:\Cart(X)\rightleftarrows E_{/W}:R,\qquad
 Lq=(\colim_K Y\to W),\quad
 Rp=(X\times_{\operatorname{const}W}\operatorname{const}V\to X),
\]
where $q:Y\to X$ is cartesian and $p:V\to W$.
A prism gives adjoint maps $Lq\to p$ and $q\to Rp$. Their
invertibility expresses the two sides of~\eqref{eq:criterion}.
Applying the forward implication to the prism for $\id_{Lq}$
makes the unit invertible. Applying the reverse implication to the
pullback prism for $\id_{Rp}$ makes the counit invertible. In particular
pulling back a colimit cocone gives a colimit cocone. For $K=\varnothing$ the
criterion says that the slice over an
initial object is terminal.

\emph{Cartesian and dependent extension.}
It remains to check the last two tests for a local array. For
$\cell{Cart}_K$ pull back the codomain fibration along
$\bar X:K^\tri\to E$. Evaluation at the apex is an equivalence
on cartesian sections, since the opposite indexing category has
an initial object. Fixing the apex arrow therefore leaves a
contractible space of choices, also after adding certificates.

For $\cell{Ind}_K$, fix $p:Y\to X$ in $\mathcal D=\Fun(L,E)$.
Start with the uncollapsed shape $\Delta^2\times L$. Fix vertex
$0$ at $X$ and edge $12$ at $p$. By the Segal condition, restriction
to $01$ identifies the resulting space of triangles up to equivalence
with $\Map_{\mathcal D}(X,Y)$. Edge $02$ now represents postcomposition
by $p$. Restriction to the union of $02$ and $12$, crossed with $L$,
is a Kan fibration by Lemma~\ref{lem:fib}. Taking its strict fiber
at $(\id_X,p)$ imposes exactly the collapse defining $J(L)$ with
the given $12$ edge. Thus the space of sections in $J(L)$ computes
\[
 \operatorname{fib}_{\id_X}\bigl(\Map_{\mathcal D}(X,Y)\to
    \Map_{\mathcal D}(X,X)\bigr)
 \simeq\Map_{\mathcal D_{/X}}(\id_X,p).
\]
This description is natural in $L$. Both sides of the restriction
test for \eqref{eq:dep} project by Kan fibrations to the space of
certified prisms. Write $\bar p$ for a fixed cartesian prism over $\bar X$.
Since the cartesian subcategories are full, the fiber calculation
above identifies the restriction on that prism with
\[
 \Map_{\Cart(\bar X)}(\id_{\bar X},\bar p)\longrightarrow
 \Map_{\Cart(X)}(\id_X,\bar p|_K).
\]
Evaluation at the apex identifies the source with the section
space of the apex display. The map is the action of $R$ on
mapping spaces, hence an equivalence by descent.
Lemma~\ref{lem:fib} makes these maps trivial Kan
fibrations and also handles the horn list.
\end{proof}

\subsection{The horizontal direction}

\begin{lemma}\label{lem:params}
Every local $Z$ admits an algebra structure. For each $r\in\R$
the following restriction is a trivial Reedy fibration.
\begin{equation}\label{eq:triv}
       \hh{B_r}{Z}\ra\hh{A_r}{Z}.
\end{equation}
\end{lemma}
\begin{proof}
For any monomorphism $j$ the map $\hh{j}{Z}$ is a Reedy fibration.
Test against horizontal boundaries crossed, by pushout product,
with vertical horns. After adjunction the test against $Z$ is an
objectwise trivial monomorphism. At a certificate sort the horizontal
shape is evaluated on vertices, which preserves the inclusions and
pushouts in question. Lemma~\ref{lem:fib} applies.

To test equivalence at horizontal level $n$, consider $Z^{\hsh{\Delta^n}}$. Its
underlying simplicial space presents $\Fun([n],E)$. For test $a$ its certificate space is
\[
 \un Z[B_a\times\Delta^n]\times_{\un Z[B_a]^{n+1}}(M_a Z)^{n+1}.
\]
The formula follows by tensoring the representable $\cmark a$ and
taking maps to $Z$. The pullback computes a homotopy pullback since
\eqref{eq:valid} is a fibration. The underlying simplicial space
is complete Segal by \cite[Corollary 7.3]{Rezk}. Limits, colimits and the two conditions
in~\eqref{eq:criterion} are all tested pointwise here. Thus the cotensor is
local, including fibrancy
of the mark maps. The isomorphism
\[
 \hh{A}{Z}_{n,\bullet}\cong\Map_v(A,Z^{\hsh{\Delta^n}})
\]
now lets us apply Lemma~\ref{lem:detect} at every $n$. Together
with the Reedy fibration already proved this gives \eqref{eq:triv}
for the initial list.

For any bisimplicial monomorphism $i$, mapping $r\square i$ into $Z$
gives the exponential comparison of~\eqref{eq:triv} against $i$.
Indeed a lift for $\hh{r\square i}{Z}$ against $j$ corresponds to
a lift for $\hh{r}{Z}$ against $i\square j$ by the two adjunctions.
If $i$ and $j$ are monic then so is $i\square j$. This handles all
relative instances, and proves the assertion for the product of
\emph{any} listed rule with any $\V$-small monomorphism.
Choose sections by lifting against the inclusion of the empty parameter
object. For a trivial Reedy fibration $U\to V$ the vertical space of
sections is contractible, being the fiber over the identity of
$(U^V)_0\to(V^V)_0$, a trivial Kan fibration.
\end{proof}

\subsection{The category of models}

For arbitrary $P$ let $A_P$ be the category presented by a complete
Segal replacement of $\un P$. Each vertex of $M_aP$ gives a
$B_a$-diagram in $A_P$. Define $\Mod_P(E)$ as the full subcategory
of $\Fun(A_P,E)$ on functors carrying these diagrams to universal
cones. This is independent of the replacement, since comparison
equivalences carry the specified diagrams to equivalent diagrams.
The exponential $(\un Z)^{\un P}$ presents $\Fun(A_P,E)$ by the
cartesian model structure, in which every object is cofibrant.
In particular this definition does not require $\un P$ to be Segal.
The following comparison explains the choice $\pi(m_a)=[0]$.

\begin{proposition}\label{prop:hom}
For $Z$ local the bisimplicial object $\hh{P}{Z}$ is a complete Segal
space presenting $\Mod_P(E)$. If $P$ is local it presents the full
category of geometric functors, including noninvertible transformations.
\end{proposition}
\begin{proof}
Put $W=(\un Z)^{\un P}$, a complete Segal space by \cite{Rezk}.
Writing $\cosk_0$ for horizontal right Kan extension from level zero,
we have the strict formula
\[
 \hh{P}{Z} =
 W\times_{\cosk_0\prod_a\un Z[B_a]^{M_aP}}
              \cosk_0\prod_a(M_a Z)^{M_a P}.
\]
Indeed the tensor requests lifts of marks only at horizontal vertices.
Each certificate map in~\eqref{eq:valid} is a trivial fibration onto a union of
components. Exponentiating by $M_aP$ and taking products preserves
this factorization, since a homotopy of diagrams preserves validity.
The inverse image in $W_0$ is a union $V$ of components. A map
$M_aP\to\un Z[B_a]$ lands in the valid union precisely when all
its vertices do. Hence $V$ imposes exactly the stated conditions.
At horizontal level $p$ the subspace $W|_V$ is the inverse image
of $V^{p+1}$ along the vertex map $W_p\to W_0^{p+1}$. Thus
$\hh{P}{Z}\to W|_V$ is a trivial Reedy fibration, since $\cosk_0$
preserves trivial fibrations by adjunction. The full subspace $W|_V$
has the same matching conditions over its vertices since every
positive-dimensional boundary contains all vertices. Its Segal
maps restrict those of $W$, and completeness restricts because
$V$ is a union of components. Thus it presents the required full
subcategory. When $P$ is local, every universal cone of the listed
shapes has a certificate. Preserving their validity is precisely
the condition of being geometric. Forgetting the lifts commutes
with composition.
\end{proof}

\section{Initiality and completeness}\label{sec:class}

The free construction in Section~\ref{sec:terms} assigns operations
to its output. We now forget the choices and ask what is still
determined by the generators.

\begin{theorem}[Relative initiality]\label{thm:initial}
For any $P$ and local $Z$, restriction along the unit is a trivial
Reedy fibration
\begin{equation}\label{eq:rest}
                 \hh{TP}{Z}\ra\hh{P}{Z}.
\end{equation}
Writing $\Syn(P)$ for the category presented by $\un{TP}$, this
restriction induces \eqref{eq:main}.
\end{theorem}
\begin{proof}
Each summand of the attaching map of~\eqref{eq:attach} is
$r\square(L_r^\alpha\to H_r^\alpha)$. The parameter objects may be
large. The lifting argument of Lemma~\ref{lem:params} applies to
monomorphisms of any size in $\V$. Mapping one step into $Z$ thus
gives a pullback of a product of trivial Reedy fibrations, since
$(-)\odot R_{p,q}$ preserves the pushout for every $(p,q)$. For a
fixed monomorphism $U\into V$ an extension problem for \eqref{eq:rest}
has a prescribed $U$-family on $TP$ and a $V$-family on $P$.
At stage $\alpha+1$ lift the existing $V$-family relative to that
$U$-family using the one-step fibration. At a limit ordinal the
compatible families give the required map out of the union. This
works through $\kappa$, giving the claimed lifting property without
choosing any algebra structure on $Z$. The underlying array of $FP$
is local by Lemma~\ref{lem:detect}. Proposition~\ref{prop:hom}
identifies the two sides and their restriction, since the generator
map $A_P\to\Syn(P)$ sends certificate vertices to universal cones.
Restriction is natural in the presentation and in the target.
\end{proof}

If $Z$ has chosen operations, the isomorphism \eqref{eq:enradj}
provides a section of~\eqref{eq:rest}. Its image consists exactly of
the families preserving those choices. The other lifts in~\eqref{eq:rest} need
only preserve certificates. The contractibility
of the fiber compares the lifts by homotopies.

\begin{corollary}[Strict interpretations]\label{cor:strict}
Write $\nerve$ for the complete Segal nerve. Let $\K$ have all presentations as objects and
$\K(P,Q)=\hh{P}{TQ}$ with the substitution of
Theorem~\ref{thm:subst}. Free extension gives an enriched functor
to the category of local arrays with all array maps. It is a levelwise weak
equivalence on each hom object and essentially
surjective on objects up to equivalence. In particular,
\[
 \K(P,Q)\simeq\nerve\Fun_{\geo}(\Syn(P),\Syn(Q)).
\]
\end{corollary}
\begin{proof}
The map on hom objects is the section of~\eqref{eq:rest} for $Z=TQ$
given by free extension. It is a levelwise weak equivalence by two out of three.
The strict substitution equations make these sections compatible
with composition. For local $Z$, $\eta_Z$ is geometric because it
preserves marks. A retraction $TZ\to Z$ is supplied by a choice of
algebra. Its other composite is equivalent to the identity by
Theorem~\ref{thm:initial}, since the restrictions agree. Every logos can be marked
canonically.
\end{proof}

\paragraph{Derived operations.}
Suppose $u:A\into B$ induces a trivial Reedy fibration
$\hh{B}{Z}\to\hh{A}{Z}$ for every local $Z$. There is a way to
use $u$ as a rule while keeping the same monad. Take $Z=TA$ and
choose $b:B\to TA$ extending $\eta_A$. For any algebra $Y$, the map
\[
 \hh{A}{\UU Y}\longrightarrow\hh{B}{\UU Y},\qquad
                      f\longmapsto f^\sharp b
\]
is a bisimplicial section by Theorem~\ref{thm:subst}. Every algebra
map preserves it strictly, by uniqueness of free extension.
The same argument works separately for each relative instance
$u\square i$ by the lifting argument of Lemma~\ref{lem:params}.
We fix one choice for each instance that we use.
Proposition~\ref{prop:admiss} gives a converse using free algebras alone.

When $A$ and $B$ are small one may also add $u$ to the rule list.
The free models before and after the addition are equivalent under
$P$ by Theorem~\ref{thm:initial}. In particular $\cell{Cart}$ and
$\cell{Ind}$ are conservative additions since the preceding tests
already force locality.

\subsection{Comparison with small geometric classifiers}

For a small $P$, choose a small $A=A_P$, using complete Segal
replacement in $\U$ after recoding the underlying cells. Its marked diagrams
are the images of the certificate vertices of $P$. Indeed the
certificate spaces impose no further conditions by
Proposition~\ref{prop:hom}. Write $QA$ for the small free finite-limit
completion and put
\[
 \Spc[A]=\hP(QA),\qquad
 j:A\to QA\to\Spc[A],\qquad
 \hP(B)=\Fun(B^\op,\Spc_\U).
\]
Let $S_P$ consist of the maps from a marked limit vertex to the limit
of its base and from the colimit of a marked base to its
cocone vertex, all taken after $j$. Write $S^c$ for the least strongly
saturated, base-change-stable class containing $S$.

\begin{proposition}\label{prop:class}
For small $P$ there is an equivalence under the presentation
\begin{equation}\label{eq:class}
                  \Syn(P)\simeq \Spc[A]//S_P^c.
\end{equation}
Every Grothendieck logos has such a presentation.
\end{proposition}
\begin{proof}
Proposition~\ref{prop:hom} identifies the models of $P$, including
their transformations, with the models of the marked category $A$
in the sense of Part~I. For a small finitely complete $B$ and any
logos $E$, restriction along Yoneda gives \cite[Lemma 3.1]{HTL}
\begin{equation}\label{eq:lexext}
  \Fun_{\geo}(\hP(B),E)\simeq\Fun^\lex(B,E).
\end{equation}
Applying this to $QA$ identifies geometric functors out of
$\Spc[A]$ with arbitrary functors on $A$. Such a functor is a model
precisely when its extension inverts $S_P$. Its kernel is strongly
saturated and closed under base change, with all closure operations
taken in $\U$ even when $E$ has larger mapping spaces.
By \cite[Proposition 3.2]{HTL}, using the left exact localization
of \cite[Proposition 4.2.3 and Theorem 4.3.3]{ABFJ}, the quotient
in~\eqref{eq:class} is a Grothendieck logos with this universal
property. Applying Theorem~\ref{thm:initial} in both directions gives
the equivalence under $P$.

Conversely, the proof of \cite[Lemma 4.1]{HTL} presents any
Grothendieck logos by a small category $A$ of $\tau$-compact
objects for some infinite regular $\tau<\kappa$. The marks are
terminal objects, pullbacks and $\tau$-small colimits. Choose a
small quasicategory representing $A$, form its horizontal array,
and attach $\cmark a$ along $\hsh{B_a}$ for a chosen cone or cocone
over each required diagram. This adds only certificates. The
underlying horizontal array still presents $A$ by
\cite[Theorem 4.11]{JT}. There are fewer than $\kappa$ diagrams by
inaccessibility, and each added sort is small. By
Proposition~\ref{prop:hom} the resulting small array has exactly
the required category of models in every $E$.
\end{proof}

This proves Theorem~\ref{thm:intro}. The comparison in~\eqref{eq:class} is
unique up to contractible choice under the
generators. It makes no assertion about conversion in another
presentation.

\subsection{Boundary judgments}

For a small inclusion $u:A\into B$ and an array $a:A\to TP$, write
$P\vdash\operatorname{Ext}_u(a)$ if there is a compatible array of
terms $b:B\to TP$ with $bu=a$. This judgment permits an arbitrary
small boundary and has a space of witnesses, the fiber of
$\Map_v(B,TP)\to\Map_v(A,TP)$.

\begin{corollary}[Completeness with boundary]\label{cor:complete}
The extension judgment holds if and only if for every interpretation
$g:TP\to Z$ into a local array the interpreted boundary $ga$ admits
an extension up to homotopy. For small $P$ it suffices to test
Grothendieck logoi. The same statement holds for higher boundary
judgments by replacing $u$ with a pushout product with a parameter
boundary.
\end{corollary}
\begin{proof}
An array of terms is sent to an extension by every interpretation.
Conversely take the identity interpretation. By
Proposition~\ref{prop:class} it is among the allowed tests also in the
small case. Since $\Map_v(u,TP)$ is a Kan fibration, a homotopy to the
required boundary can be lifted to make that boundary exact.
Proposition~\ref{prop:free} supplies a bounded derivation of
the small array. For fixed $P\to Z$, the fiber of~\eqref{eq:rest}
is contractible. Hence two extensions $g_0,g_1:TP\to Z$ of that
model are joined by a vertical path. Applying that path to $a$ and
lifting along the Kan fibration $\Map_v(u,Z)$ transports an extension
of one boundary to an extension of the other. Hence a single extension
of each model suffices for the test.
\end{proof}

For example, invertibility of a derived arrow can be expressed by
extending its edge to $N\mathcal I$. This detects an equivalence in
a complete Segal space. The assertion uses all models in the
indicated range. It does not require points of the classifying topos. More generally, by
Proposition~\ref{prop:hom} the entire space of witnesses is the
homotopy fiber at the model specified by $a$ of
\[
       \Mod_B(\Syn(P))^\simeq\longrightarrow\Mod_A(\Syn(P))^\simeq .
\]
Indeed the vertical mapping complexes compute the cores, and
their restriction is already a Kan fibration.

\subsection{Axioms on derived expressions}

Suppose an axiom asks that a comparison obtained by pulling back
a colimit be invertible. The comparison is a term of $TP$. To keep
the axiom in the original language of presentations, we must name
the term together with enough of its derivation.

\begin{lemma}[Naming]\label{lem:name}
Every small collection of cells of $TP$ is contained in a subarray
$P\subseteq P'\subseteq TP$ obtained from $P$ by adding fewer than
$\kappa$ cells. For every local $Z$ both restrictions
\[
 \hh{TP}{Z}\longrightarrow\hh{P'}{Z}\longrightarrow\hh{P}{Z}
\]
are trivial Reedy fibrations. In particular $P'$ has the same
classifier under $P$ and is small if $P$ is small.
\end{lemma}
\begin{proof}
Filter each inclusion $L_r^\alpha\into H_r^\alpha$ by attaching
bisimplices along their boundaries, in increasing total degree.
Every bisimplex has a unique expression by horizontal and vertical
surjections from one nondegenerate in both directions. This follows
by first removing horizontal degeneracies and then vertical ones,
since the two directions commute and every degeneracy has a face
retraction. Thus at each step the attaching maps are coproducts of
$\partial R_{p,q}\into R_{p,q}$. Write $L\subseteq N\subseteq H$
for an intermediate parameter subobject and use the stages
\[
       (B_r\odot N)\cup(A_r\odot H)\ \subseteq\ B_r\odot H .
\]
The characteristic map $R_{p,q}\to H$ can identify boundary cells.
Off the boundary it is injective in each bidegree, and the images of
different interiors are disjoint by the unique degeneracy
decomposition. The part already present in $B_r\odot R_{p,q}$ is
therefore
\[
       (B_r\odot\partial R_{p,q})\cup(A_r\odot R_{p,q}).
\]
At a certificate sort we evaluate the parameter at horizontal
degree zero. If $p>0$, all horizontal vertices already lie on
the boundary. For $p=0$ only the vertical boundary remains.
Pushing the filtration out along the original attaching map thus
refines $P\into TP$ into pushouts of
$r\square(\partial R_{p,q}\into R_{p,q})$. Well order simultaneous
attachments within each step.

Select the attachments introducing the requested cells. For each
selected attachment include the earlier attachments introducing the
images of all cells of its attaching domain outside $P$. This includes
both the input and the previously fixed output on the boundary. Iterate this selection
countably many times. Each attaching domain has fewer than $\kappa$
cells, so by regularity and $\omega<\kappa$ the selected set of
attachments and the union of their new cells are small. In the
original order these attachments give a subarray, since every
attaching map factors through the selected predecessors together
with $P$. In each sort a pushout along an inclusion adds exactly
the complement, even for a noninjective attaching map. Inductively
the smaller pushouts embed into the original ones, and at limits the
embeddings pass to unions.

Apply the lifting argument of Theorem~\ref{thm:initial} to the
selected composite. This proves the assertion for the second
restriction. The first is a Reedy fibration by monicity and the
proof of Lemma~\ref{lem:params}. It is a levelwise weak equivalence
by two out of three. In particular an interpretation of the names extends to all terms,
even relative to a parameter boundary. Applying \eqref{eq:main} to the second
restriction gives the equivalence of classifiers under $P$.
\end{proof}

For instance, for a derived arrow $f$ over a small $P$ choose such
a $P'$ containing its edge. The small presentation
\[
              P'[f^{-1}]=P'\amalg_{\hsh{\Delta^1}}\hsh{N\mathcal I}
\]
classifies models inverting $f$. To see this, map the pushout into
a local array. Restriction from the walking isomorphism to its arrow
is a Kan fibration on cores with contractible fibers exactly over
equivalences, and at horizontal level $n$ the same assertion holds
in $\Fun([n],E)$. Invertibility is pointwise. Hence this is the full
subcategory on the desired models. The result is independent up to
equivalence under $P$ of the names chosen. Likewise one can attach a
certificate to a named cone, or adjoin a witness with a prescribed
boundary. The latter remembers the chosen witness whenever the
space of witnesses is not contractible. In particular adjoining a
path and declaring two raw cells judgmentally equal are different
operations.

The next rank concerns the ordinary endofunctor on raw arrays.
The semantic monads of \cite[Proposition 7.4]{HTL} have different
base categories.

\begin{proposition}[Arity of the syntax]\label{prop:rank}
The endofunctor $T$ on arrays preserves $\kappa$-filtered colimits.
For every infinite regular $\mu<\kappa$ it fails to preserve some
$\mu$-filtered colimit.
\end{proposition}
\begin{proof}
For each rule both hom objects defining its section preserve
$\kappa$-filtered colimits in the second variable, degreewise by the
size of $A_r\odot R_{p,q}$ and $B_r\odot R_{p,q}$. Each
cell has fewer than $\kappa$ restrictions, so all compatibility
equations for a map from either array can be checked at one stage.
Thus the ordinary
forgetful functor from algebras creates these colimits. Its left
adjoint preserves colimits, so their composite $T$ preserves
$\kappa$-filtered colimits.

Let $I$ be a discrete set of $\mu$ symbols and take the
$\mu$-filtered union of the subpresentations $J\subset I$ of size
$<\mu$. In $TI$ form the coproduct of all generators by
$\cell{HC}_I$. If its vertex came from $TJ$, choose $i\in I\setminus J$.
Two assignments into spaces, one constantly empty and one empty except
for a point at $i$, agree on $J$. Their extensions restricted to $TJ$
are equivalent by Theorem~\ref{thm:initial}. On the proposed vertex
they have values the empty space and the point. This is impossible
even up to equivalence. The comparison fails surjectivity on vertices.
\end{proof}

\subsection{A test for derived rules}

Write $i_{p,q}:\partial R_{p,q}\into R_{p,q}$. For a small
inclusion $u:A\into B$, denote the domain and codomain of
$u\square i_{p,q}$ by $A_{p,q}'$ and $B_{p,q}'$. These shapes
specify the input and output when all faces of a parameter have
already been filled.

\begin{proposition}[Testing a rule on its own premises]\label{prop:admiss}
The following conditions are equivalent.
\begin{enumerate}
\item For every local $Z$, the map $\hh{B}{Z}\to\hh{A}{Z}$ is a
trivial Reedy fibration.
\item For each $p,q\geq0$ the unit on $A_{p,q}'$ extends to an
array map $B_{p,q}'\to T A_{p,q}'$.
\item For every small bisimplicial inclusion $i$, restriction along
$u\square i$ admits a bisimplicial section on every algebra, natural
in parameterized algebra maps.
\end{enumerate}
When these conditions hold, the bisimplicial set of such natural
sections for each fixed instance is contractible.
\end{proposition}
\begin{proof}
The first condition gives the second by lifting the unit against
$i_{p,q}$ in the local target $T A_{p,q}'$. Conversely, choose
operations on $Z$ by Lemma~\ref{lem:params}. A lifting problem
against $i_{p,q}$ is a map $a:A_{p,q}'\to Z$. Compose the extension
in the second condition with $a^\sharp$. The result solves this
problem. The bisimplex boundaries generate the monomorphisms by
the filtration in Lemma~\ref{lem:name}, so the first condition follows.
The third condition implies the second by taking $i=i_{p,q}$ and
evaluating at the unit.

For the remaining implication put $v=u\square i:C\into D$.
The first condition for $u$ implies it for $v$ by the pushout
product argument of Lemma~\ref{lem:params}. Write $G_C(Y)=\hh{C}{\UU Y}$.
By an $L$-family of natural sections we mean maps
$s_Y:G_C(Y)\times L\to G_D(Y)$ over $G_C(Y)$ satisfying
\[
 h_*s_Y(f,\ell)=s_{Y'}(h_* f,\ell)
\]
as maps on $\hh{Y}{Y'}_{\rm alg}\times G_C(Y)\times L$.
We may form the object of these sections in the auxiliary universe.
It has a $\V$-small representative, namely the strict fiber
\[
 \{\eta_C\}\times_{\hh{C}{TC}}\hh{D}{TC}.
\]
Indeed an $L$-family of sections sends the unit in $FC$ to an
$L$-family $b$ in this fiber. Naturality with respect to the
parameterized free extension of each $f:C\to\UU Y$ forces its
value to be $f^\sharp b$, with the parameters pulled back to their
product. Conversely this formula gives a natural family and recovers
$b$ at the unit. This is the enriched Yoneda argument for
\eqref{eq:enradj}. The fiber maps by a trivial Reedy fibration
to the point. This proves existence and the last assertion.
\end{proof}

The test at $(0,0)$ alone has less force. For example, the rule
$\varnothing\into\hsh{\Delta^0}$ has a natural choice of output,
the terminal object. In spaces the space of possible outputs also
contains the empty space, in a different component. If the unit passed the test at $(0,1)$, we could
interpret the two generating vertices by the empty space and the
point. Free extension would give a vertical path between them.

\subsection{Other algebraic signatures}

Keep the categorical and fibrancy rules and take at most $\kappa$
certificate sorts with small underlying shapes. Take at most $\kappa$ further
monic tests $r$ between small
arrays. Suppose targets passing the vertical tests are
closed under the cotensors by $\hsh{\Delta^n}$, and each certificate map
is a trivial fibration onto a union of components as in~\eqref{eq:valid}. Then
the same construction with relative instances
gives the enriched term monad and relative initiality for the new
signature. Indeed the cotensor hypothesis transfers
the tests to all horizontal levels in Lemma~\ref{lem:params}. The
certificate hypothesis identifies the full categories of maps by
Proposition~\ref{prop:hom}. Free substitution itself only uses the
arity and monomorphism hypotheses.

For finite limits alone, keep $\cell{One}$, $\cell{PB}$ and
their comparisons. For small colimits alone, keep $\cell{HC}_K$
and its comparison for every $K$. In either case retain only the
corresponding certificate sorts, together with the categorical and
fibrancy rules and the relative instances of the retained rules.
Pointwise computation verifies the cotensor hypothesis. This gives
the left exact and the cocomplete calculi, respectively.

\section{Dependent judgments and descent}\label{sec:dependent}

Write $C$ for $\un{TP}$ and for the category it presents. A context $\Gamma$
is a vertex of $C$. A judgment
$\Gamma\vdash A\ \cell{type}$ is an arrow $p_A:\Gamma.A\to\Gamma$.
A term is a triangle with $12$ edge $p_A$ and $02$ edge
$\id_\Gamma$. Concretely the space of terms is the fiber
\begin{equation}\label{eq:terms}
 \Tm_P(\Gamma,A)=
 \operatorname{fib}_{(\id_\Gamma,p_A)}
 \bigl(C[\Delta^2]\to
       C[\Delta^{\{0,2\}}\cup\Delta^{\{1,2\}}]\bigr).
\end{equation}
Its simplices are the higher terms. The restriction is a Kan
fibration. The triangle calculation in Lemma~\ref{lem:detect} identifies
this fiber with $\Map_{C_{/\Gamma}}(\id_\Gamma,p_A)$. For small $P$, \eqref{eq:class}
identifies this whole space with the space of sections in the
Grothendieck classifier. The category of types is presented by the
fiber of target evaluation on the arrow category over $\Gamma$.
Maps of types can be represented by triangles over $\Gamma$ in which the
$02$ edge can be any specified source display.

Reindexing $A[\sigma]$ along
$\sigma:\Delta\to\Gamma$ is the display in the marked pullback
of $p_A$ along $\sigma$. A dependent sum is the composite of two
displays, chosen by the spine rule. The identity family is the diagonal
$\Gamma.A\to\Gamma.A\times_\Gamma\Gamma.A$, obtained by comparison
with the pullback. Its value at a pair of terms is the corresponding
pullback of the diagonal. Reflexivity is induced by its identity
triangle. For two terms $s,t$ of $A$, applying the section functor
to the pullback in the slice gives
\[
 \Tm_P(\Gamma,\operatorname{Id}_A(s,t))
 \simeq \operatorname{Path}_{\Tm_P(\Gamma,A)}(s,t).
\]
An iterated pullback is canonically equivalent to pullback along the
composite by pasting. The calculus retains both names in $TP$.

\subsection{Formation over a context}

In the arrow model of the slice a $K$-diagram of types over
$\Gamma$ consists of $D:K\to C$ and a transformation
$D\to\operatorname{const}_K\Gamma$. Applying $\cell{HC}_K$ to
$D$ produces a cocone $\bar D$. We still need a map from its apex
to $\Gamma$ compatible with the given transformation.

More generally, fix a second cocone $\bar E$ and a transformation
$D\to\bar E|_K$. The required extension has underlying inclusion
\[
 (\partial\Delta^1\times K^\tri)\cup(\Delta^1\times K)
       \ \into\ \Delta^1\times K^\tri
\]
with the source colimit certificate retained on both sides. Since $\bar D$ is
a left Kan extension from $K$, restriction
on the mapping spaces from $\bar D$ to $\bar E$ is an equivalence.
The fixed-end restriction is a Kan fibration by
Lemma~\ref{lem:fib}. Varying the ends gives an equivalence over
their space, and the same argument in $\Fun([n],C)$ proves this
at every horizontal level. As in Lemma~\ref{lem:params}, the
resulting map is a trivial Reedy fibration.
The derived operation of Section~\ref{sec:class} therefore gives
an extension, including its relative instances. With $\bar E$
constant at $\Gamma$ we obtain the display $\colim_K D\to\Gamma$.
This is the colimit in the slice since the projection creates
colimits.

\subsection{Gluing and elimination}

Let $\bar X:K^\tri\to C$ be a marked colimit with apex $W$ and
write $X=\bar X|_K$. In the
next display each vertical arrow represents a family and the input includes
pullback certificates for the squares over $K$.
\[
\begin{tikzcd}[column sep=3.4em]
 Y_i\arrow[r]\arrow[d] & Y_j\arrow[r,dashed]\arrow[d]&
 V\arrow[d,dashed,"p"]\\
 X_i\arrow[r] & X_j\arrow[r] & W
\end{tikzcd}
\]
Apply $\cell{HC}_K$ relative to $\{1\}\into\Delta^1$ in the horizontal
parameter. This keeps the entire bottom cocone fixed, extends the
transformation, and gives a marked upper colimit. Apply $\cell{Desc}$
to certify every remaining square. Denote the new display $V\to W$
by $\cell{Glue}(Y)$. Conversely, for $p:V\to W$ the rule
$\cell{Cart}_K$ constructs its family of pullbacks. The rule
$\cell{Stab}$ certifies the upper colimit.

\begin{theorem}[Gluing with boundary]\label{thm:glue}
These two constructions give inverse equivalences of categories
\[
 C_{/W}\simeq\Cart(X)\simeq\lim_{k\in K^\op}C_{/X_k}.
\]
For a type $A$ over $W$, with its cartesian restriction $A_k$, they
induce an equivalence
\begin{equation}\label{eq:elim}
  \Tm_P(W,A)\simeq
       \lim_{k\in K^\op}\Tm_P(X_k,A_k).
\end{equation}
Fix a certified prism of shape $D_K^{cp}$. A compatible family
of local terms, given by an actual filling of $J(K)$ with the
specified $12$ face, extends to $J(K^\tri)$ with exactly that
restriction. For a small parameter inclusion
$U\into V$ one may also prescribe the extension over $U$, provided
it agrees there with the local terms over $V$.
\end{theorem}
\begin{proof}
Fix the lower certified cocone $\bar X$. Form three complete Segal
spaces as fibers of the hom objects in Proposition~\ref{prop:hom}.
They fit into a span
\[
                  \mathcal Q\longleftarrow\mathcal H
                         \longrightarrow\mathcal B_W.
\]
Here $\mathcal H$ parametrizes certified prisms over $\bar X$,
$\mathcal Q$ retains only the certified cartesian family on $X$,
and $\mathcal B_W$ retains only the arrow into $W$. Before imposing
the marks, restriction to the prescribed lower face is a fibration
between complete Segal spaces by the cartesian model structure.
Imposing validity picks out full subcategories. Over these the
certificate choices give trivial Reedy fibrations by the vertex
formula in Proposition~\ref{prop:hom}. Thus $\mathcal Q$ presents
$\Cart(X)$ and $\mathcal B_W$ presents $C_{/W}$.

Both projections are trivial Reedy fibrations. For the left
projection, first forget the cone pullback certificates using
$\cell{Desc}$ and then the upper cocone using
$\cell{HC}_K\square(\{1\}\into\Delta^1)$, retaining the pullback
certificates on $K$. For the right projection, forget the upper
colimit certificate using $\cell{Stab}$ and then restrict by
$\cell{Cart}_K$, retaining the lower colimit certificate.
Each step is a base change of a map in Lemma~\ref{lem:params}.

The specified operations give bisimplicial sections of the two
arrows. Following each section by the opposite projection gives
inverse equivalences. By the prism calculation of
Lemma~\ref{lem:detect} these are the total colimit and cartesian
restriction functors, including their action on transformations.
Indeed the same calculation in $\Fun([n],C)$ uses pointwise
pullbacks and colimits and commutes with restriction in $[n]$.
Taking maps out of the identity family
gives \eqref{eq:elim} because mapping spaces in the limit of categories
are computed by limits at the given objects. In the triangle model a
point of the limit is represented by a filling of $J(K)$, including
the transition homotopies and all higher coherences.
The rule $\cell{Ind}_K$ fills $J(K^\tri)$, and the restriction
equation in~\eqref{eq:judgment} fixes the data on $J(K)$.
For $U\into V$ the domain of the relative rule records the whole
prism and $J(K)$ over $V$, together with $J(K^\tri)$ over $U$.
The section equation fixes both restrictions. If the prism is
valid but only partially certified, the trivial fibrations in~\eqref{eq:valid}
supply the missing certificates relative to the
ones already given.
\end{proof}

The join construction of \cite[Proposition 64]{Mar} starts with
a display over the apex and local triangles into that display.
Here we keep an entire certified cartesian prism and extend a
section of its restriction to $K$. Composing with the pullback
projections compares the two descriptions of the local section
space. It need not identify their chosen simplices literally.

\begin{example}[A loop in the boundary]\label{ex:loop}
Return to the pushout of Section~\ref{sec:intro}. Take $1\leftarrow
1\amalg1\to1$ with both maps given by the fold. Its pushout in spaces is
$S^1$. A cartesian family amounts to two fibers
$A,B$ and two equivalences $u,v:A\simeq B$, after eliminating the
redundant middle fibers. Equivalently it is $A$ with monodromy
$v^{-1}u$. Its sections form the space
\[
  \sum_{a\in A}\operatorname{Path}_A(v^{-1}u(a),a).
\]
Indeed a section first gives $a,b$ and two paths $u(a)\simeq b$,
$v(a)\simeq b$. Eliminating $b$ and one path gives the formula.
For $A$ the discrete two-point space and monodromy the transposition,
there are no sections although every fiber is inhabited. This is the double cover in
\cite[Theorem 60]{Mar}. For trivial monodromy one gets the free
loop space of $A$.
\end{example}

\subsection{Delooping a group object}

We implement the effectiveness argument of
\cite[Lemma 6.1.3.17 and the proof of Proposition 6.1.3.19]{HTT}
in the calculus. A group object has the following countable presentation.
Take the horizontal shape $N(\Delta^\op)$ and its generating
simplicial object $X_\bullet$. Mark $X_0$ terminal. For each
$[n]=S\cup S'$ with $S\cap S'=\{j\}$ mark the square of restrictions
to $S,S'$ and $\{j\}$ as a pullback. In symbols these axioms require
\[
       X_n\simeq X(S)\times_{X(\{j\})}X(S').
\]
The indicated square, including its commuting triangles, is already
part of the generating shape. These are precisely the groupoid object
conditions \cite[Proposition 6.1.2.6]{HTT} with terminal degree zero.
The adjacent-interval cases give the multiplication data. The other
decompositions encode invertibility. Put $G=X_1$ and use
$\cell{HC}_{N(\Delta^\op)}$ to form $BG=|X_\bullet|$.

\begin{proposition}\label{prop:deloop}
The rules give a pullback certificate for
\[
\begin{tikzcd}[column sep=2.8em, row sep=1.4em]
 G \arrow[r,"d_0"]\arrow[d,"d_1"']& X_0 \arrow[d]\\
 X_0\arrow[r] & BG .
\end{tikzcd}
\]
In particular $G\simeq\Omega BG$ at the point $X_0\to BG$. Types
over $BG$ correspond to cartesian families on $X_\bullet$.
\end{proposition}
\begin{proof}
First drop the assumption that $X_0$ is terminal. For any groupoid
object $X_\bullet$ put $Y_n=X([n]\cup\{+\})$ by adjoining a last
element. Restriction gives $Y_\bullet\to X_\bullet$ and selection
of $+$ gives an augmentation to $X_0$. The transformation is
cartesian and the augmentation is colimiting
\cite[Lemma 6.1.3.17]{HTT}. For cartesianness, a map
$\alpha:[m]\to[n]$ extended by $+$ identifies the edges
$\{m,+\}$ and $\{\alpha(m),+\}$. The marked decompositions at
$m$ and $\alpha(m)$ express the naturality square as a base change,
even for a degeneracy. The augmentation has an extra degeneracy
duplicating the last element.

To see the actual prism, adjoin a terminal object $*$ to $\Delta^\op$.
Define an endofunctor $H$ by adjoining $+$ to ordinary ordinals,
sending $*$ to $[0]$, and sending $[n]\to *$ to the opposite of
the selection of $+$. The inclusions of the old ordinals and the
map $[0]\to *$ determine a natural transformation $H\to\id$.
Precomposing the chosen cocone on $X_\bullet$ with its nerve gives
the prism with apex map $X_0\to |X_\bullet|$.
Lemma~\ref{lem:detect} supplies the upper colimit and transition
pullback certificates. Applying $\cell{Desc}$ at degree zero gives
\[
              X_1\simeq X_0\times_{|X_\bullet|}X_0 .
\]
The indexing shapes and the requested family of certificates are
small, so Lemma~\ref{lem:name} supplies names for them.

The augmentation $X_\bullet\to |X_\bullet|$ induces a map from
$X_\bullet$ to the \v Cech
nerve of $X_0\to |X_\bullet|$. It is an equivalence in degrees
zero and one by the square just obtained, hence in all degrees by
the Segal condition. This proves effectiveness for every groupoid
object. When $X_0$ is terminal it identifies the group object with
the loop group of $BG$. The claim about types follows from
Theorem~\ref{thm:glue}.
\end{proof}

\subsection{Geometric propositional operations}

A proposition over $\Gamma$ is a display whose diagonal is an
equivalence, that is, a subobject of $\Gamma$. This is a boundary test using
$N\mathcal I$. Conjunction
is pullback. For a display $f:X\to Y$ form the augmented \v Cech
nerve with terms $X^{\times_Y(n+1)}$. The entire diagram can be
constructed by finite-limit right Kan extension from the augmentation
and degree zero, equivalently by taking the relative coskeleton in
the slice. The indexing shape is small. Each required diagram and
certificate in $TP$ is a term array by Proposition~\ref{prop:free}.

Write the induced factorization as
\[
       X\xrightarrow{p}Q=|\check C_\bullet(f)|\xrightarrow{m}Y .
\]
Effectiveness, proved in Proposition~\ref{prop:deloop}, gives
$X\times_Q X\simeq X\times_Y X$. The Segal condition then
identifies the entire \v Cech nerves of $p$ and $f$. Pullback along
$p$ reflects equivalences by Theorem~\ref{thm:glue}, since every
level of its nerve maps to degree zero. This remains true after
any base change by~\eqref{eq:criterion}. The map
$X\times_Y X\to Q\times_Y Q$ is a composite of two such base
changes. Pulling the diagonal of $m$ back along it gives the
equivalence just established. Thus $m$ is a monomorphism.

For any subobject $T\to Y$ we have
\[
 \Map_{C_{/Y}}(Q,T)\simeq
 \lim_{[n]\in\Delta}\Map_{C_{/Y}}(X^{\times_Y(n+1)},T).
\]
Each factor is empty or contractible. If $f$ factors through $T$,
every factor is contractible by projection to a vertex. Otherwise
degree zero is empty. This proves that $m$ is the image of $f$.
Pullback preserves the \v Cech nerve levelwise and its realization
by~\eqref{eq:criterion}. Hence images commute with base change. Taking the
image of a composite gives existential
quantification, left adjoint to pullback on subobjects. Taking the
image of a small coproduct gives disjunction. Both operations are
preserved by geometric functors.

\section{Strict reindexing from the term arrays}\label{sec:indexed}

The chosen pullbacks in $TP$ compose up to equivalence. To make a
change of context act strictly we record a family at every map into
its base. Pullback of this enlarged family becomes precomposition.
Applying $F$ once more will make precomposition preserve the chosen
rule operations as well. The auxiliary arrays may have size in $\V$
even for small $P$.

For a vertex $\Gamma$ put
\[
 R_\Gamma=C^{\hsh{\Delta^1}}\times_{C,\mathrm{ev}_1}\{\Gamma\},
 \qquad r_\Gamma=\mathrm{ev}_0:R_\Gamma\to C.
\]
A context substitution is an actual array map between these
representables over $C$. Use the simplicial category $\B$ with mapping
Kan complexes
$\B(\Delta,\Gamma)=\Map^{v}_{/C}(R_\Delta,R_\Gamma)$.
Composition is literal composition over $C$. The complete Segal space
Yoneda lemma, dual to \cite[arXiv version, Theorem 3.44 and Corollary 3.50]{Ras},
says that these are representable right fibrations and that evaluation
at $\id_\Delta$ is a trivial Kan fibration
\begin{equation}\label{eq:yon}
             \B(\Delta,\Gamma)\ra\Map_C(\Delta,\Gamma).
\end{equation}
Indeed $\B$ is the full simplicial subcategory of the right
fibrations over $C$ spanned by the $R_\Gamma$. Straightening
identifies its objects with the representable presheaves, so
Yoneda identifies the category presented by $\B$ with $C$.
Each arrow has a contractible space of representatives by~\eqref{eq:yon}.
Strict composition takes place in $\B$.

Let $S_\Gamma$ be the full simplicial subspace of the fiber
\[
 (C^{\hsh{\Delta^1}})^{R_\Gamma}
       \times_{C^{R_\Gamma}}\{r_\Gamma\}
\]
on sections which take each edge to a pullback square. The projection
used here is target evaluation. The fiber is a homotopy fiber since
exponentiation preserves this fibration between fibrant objects.
All transformations over the base between such sections are allowed.
The resulting full subspace is complete Segal. The cartesian section
description gives
\begin{equation}\label{eq:sliceequiv}
 S_\Gamma\simeq\lim_{x\in R_\Gamma^\op} C_{/r_\Gamma x}
           \simeq C_{/\Gamma}.
\end{equation}
The second equivalence evaluates at the terminal object $\id_\Gamma$
of $R_\Gamma$.

Mark $S_\Gamma$ by its universal components.
These marks can be read off syntactically. At the identity vertex
a terminal display is an equivalence, detected by extension to the
walking isomorphism. Pullbacks and small colimits there are detected
by the corresponding certificates on total objects in $TP$. These
tests work because evaluation is an equivalence and the slice creates
pullbacks and colimits. Write $\widehat S_\Gamma$ for this marked array.
The slices are logoi. Indeed the prism test in a slice is computed on
the total objects. Pullback between slices preserves finite limits
and all small colimits by~\eqref{eq:criterion}.

\begin{theorem}[Strict change of context]\label{thm:index}
The assignment
\[
              \Gamma\longmapsto D_\Gamma=F\widehat S_\Gamma
\]
is a strict simplicially enriched functor on $\B^\op$ to the algebras
of the calculus, with vertical mapping spaces. Its underlying indexed
categories present the slice theory of $C$. With types the vertices of
$\UU D_\Gamma$ and terms the arrows from the chosen terminal vertex,
we have literal equalities
\begin{align*}
 A[\id]&=A,\qquad A[\sigma][\rho]=A[\sigma\rho],\\
 t[\id]&=t,\qquad t[\sigma][\rho]=t[\sigma\rho],\\
 \fillop_r(u)[\sigma]&=\fillop_r(u[\sigma]).
\end{align*}
Here $\sigma:\Delta\to\Gamma$ and $\rho:\Theta\to\Delta$ are
substitutions in $\B$. The last equation includes every specified
relative instance.
\end{theorem}
\begin{proof}
A map $f:R_\Delta\to R_\Gamma$ over $C$ acts by precomposition.
Evaluation at $\id_\Delta$ of the result is evaluation of the
original cartesian section at $f(\id_\Delta)$. Its cartesian comparison
along the arrow to $\id_\Gamma$ identifies this with pullback along
the arrow $f(\id_\Delta):\Delta\to\Gamma$ in~\eqref{eq:yon}.
We check naturality on the entire indexed category. For
$n\geq0$ put $\mathcal F_n(x)=\Fun([n],C_{/x})^\simeq$.
The presheaf $\mathcal F_n$ gives natural equivalences
\begin{align*}
 (S_\Gamma)_{n,\bullet}
   &\simeq\lim_{x\in R_\Gamma^\op}\mathcal F_n(r_\Gamma x)\\
   &\simeq\Map_{\vP(C)}(y\Gamma,\mathcal F_n)
    \simeq\mathcal F_n(\Gamma).
\end{align*}
The first step uses \eqref{eq:sliceequiv} and preservation of
limits by the functor category and the core. The second writes
the representable $y\Gamma$ as the colimit of representables over
its category of elements $R_\Gamma$. The last is Yoneda. All
three steps are natural under precomposition of right fibrations
and in the simplicial operators on $[n]$. Thus they compare
noninvertible transformations of families as well as vertical
homotopies of substitutions.

Precomposition
preserves the marks by the pullback calculation above. A vertical
simplex stays in the valid union if its vertices do, and the
inclusion of that union gives a unique lift.

Precomposition is strictly functorial. Apply the enriched free functor
$F$. Its unit is an objectwise equivalence by
Corollary~\ref{cor:strict}, natural in this entire diagram. Take as
terminal object the output of $\cell{One}$, preserved exactly by
algebra maps. Mapping spaces with this source are obtained by taking
the endpoint fiber, so the substitution maps on terms compose strictly. Preservation
of the sections gives the last equation. By the formula $f^\sharp b$
in Section~\ref{sec:class}, the same holds for derived operations.
Thus forming a small colimit, introducing its cone, extending
dependent terms and gluing families all commute strictly with
reindexing in this replacement.
\end{proof}

\begin{proposition}[Comprehension]\label{prop:repr}
For a type $A$ in $D_\Gamma$ the presheaf of pairs $(\sigma,t)$, with
$\sigma:\Delta\to\Gamma$ in $\B$ and $t$ a term of $A[\sigma]$,
is represented up to equivalence by the domain of the display corresponding to
$A$ under the slice
equivalence.
\end{proposition}
\begin{proof}
Use the total space obtained by pulling the arrow space of the
underlying complete Segal space of $D_\Delta$ back along
$\sigma\mapsto(1,A[\sigma])$. Its projection to $\B(\Delta,\Gamma)$
is a Kan fibration. To compare its source objects under reindexing,
consider the identity displays in $S_\Delta$. They are terminal
sections preserved strictly by precomposition. Their images under
the unit and the outputs of $\cell{One}$ give two sections of the
indexed full subcategories of terminal objects in $\UU D_\Delta$.
Each is a contractible groupoid preserved by reindexing. The limit
of these groupoids is contractible, giving a coherent identification
of the two sections. Concretely, the comparison rule into the chosen
terminal object gives such an equivalence from the image of the
identity display, natural because the reindexing maps preserve
the chosen operations.

For $A$ the image of a section corresponding
to $p:a\to\Gamma$, \eqref{eq:yon} and \eqref{eq:sliceequiv} identify
this space naturally in $\Delta$ with
\[
 \sum_{u\in\Map_C(\Delta,\Gamma)}
 \Map_{C_{/\Delta}}(\id_\Delta,u^*p)
     \simeq \Map_C(\Delta,a).
\]
The last space is obtained by assembling the homotopy fibers of
postcomposition with $p$. Concretely one may choose the pair at $a$
corresponding to $\id_a$. Pullback of this pair defines a map from the
representable, and the cartesian comparisons just used identify it
with the displayed equivalence. For general $A$, completeness and
essential surjectivity give a vertical path from an object of this
form to $A$. Substitution carries it to a path at every $\sigma$.
Pull back the endpoint fibration over the resulting family of paths.
By right properness of simplicial sets, both endpoint inclusions
induce objectwise weak equivalences to the
total presheaf over this interval, giving a natural zigzag between
the two presheaves of pairs.
\end{proof}

\section{A split comprehension realization}\label{sec:split}

Proposition~\ref{prop:repr} identifies a presheaf of pairs up to
equivalence. To obtain the ordinary pairing and projection equations
we now realize comprehension by chosen pullbacks. We also require extensions
of sections to commute with change of context. The key
step is to find one constructor map whose pullback along \emph{every}
parameter map is a trivial cofibration. This needs a proof even
when every object is cofibrant. For example, the inclusion of one
vertex in the nerve of the walking isomorphism is a trivial
cofibration of simplicial sets. Pulling back along the other vertex
gives $\varnothing\to *$.

\subsection{An ambient topos for large syntax}

For small $P$ the classifier \eqref{eq:class} already provides a
Grothendieck logos. For general $P$ we embed $\Syn(P)$ into one
in a larger universe. The collection of objects of this ambient
topos is taken in the auxiliary universe. Compare the free topos theorem for higher
geometric categories \cite[Theorem 7.8]{Sten}.

\begin{lemma}\label{lem:envelope}
For any logos $E$ in the sense of this paper,
$\Ind_\kappa^\V(E)$ is a Grothendieck logos relative to $\V$, and
Yoneda embeds $E$ fully faithfully into it preserving finite limits
and $\U$-small colimits.
\end{lemma}
\begin{proof}
Write $\vP(E)=\Fun(E^\op,\Spc_\V)$. Let $P_s(E)$ be the closure of
representables under $\U$-small colimits inside $\vP(E)$. It is the
free completion under these colimits \cite[Proposition 5.3.6.2]{HTT}.
It is essentially $\V$-small since the closure stabilizes by stage
$\kappa$. The extension $e:P_s(E)\to E$ of the identity is left adjoint
to Yoneda into $P_s(E)$, as one checks on representables and then by
taking the indicated colimits in the first argument.

The category $P_s(E)$ has finite limits, and both $e$ and the
inclusion $P_s(E)\into\vP(E)$ preserve them. Indeed by
\cite[Proposition 7.1]{HTL}, for any $\V$-small finitely complete category,
even with mapping spaces larger than $\U$-small, the free completion under small colimits underlies its free logos as
a finitely complete category, compatibly with the unit. Consequently
the extension of the identity is left exact. For the inclusion,
let $D\subseteq\vP(E)$ be the full subcategory generated by
representables under finite limits and $\U$-small colimits. This
closure also stabilizes by stage $\kappa$. At each step there are
fewer than $\lambda$ diagrams up to equivalence, since the objects
so far form an essentially $\V$-small category and $\lambda$ is
strongly inaccessible. Thus $D$ is essentially $\V$-small. It is a
logos by the prism criterion, since its cones and comparisons can
be tested in $\vP(E)$. Yoneda $E\to D$ is left exact. Its extension
$P_s(E)\to D$ is therefore left exact by the same proposition,
and the composite with $D\into\vP(E)$ is the inclusion by freeness.

In $\vP(E)$ let $S$ consist of all comparisons
$\colim_i yX_i\to y(\colim_i X_i)$ for $\U$-small diagrams.
This set is $\V$-small. By \cite[Lemma 4.3.2 and Theorem 4.3.3]{ABFJ}
the sheaves for $S$ form an accessible left exact localization.
Membership is tested by locality at pullbacks of the iterated diagonals
of maps of $S$, including the original maps, along maps from
representables. These tests lie in $P_s(E)$ by finite-limit closure, and $e$
inverts them since $e$ inverts $S$ and is left exact. The adjunction $e\dashv y$ makes
every representable local for the tests. All sources and targets of
the tests are $\kappa$-compact in $\vP(E)$, since evaluation preserves filtered colimits and $\kappa$-compact
objects are closed under $\kappa$-small colimits. Hence locality for these tests is
closed under $\kappa$-filtered colimits. The sheaves contain
$\Ind_\kappa^\V(E)$. Conversely any sheaf is $S$-local, hence
takes $\kappa$-small colimits in $E$ to limits. These presheaves
are exactly $\Ind_\kappa^\V(E)$ by \cite[Corollary 5.3.5.4]{HTT}.
Yoneda preserves finite limits and the reflector inverts $S$, giving
the colimit assertion.
\end{proof}

\subsection{Names and parameter objects}

Work in a type-theoretic model topos $\M$ for the ambient
Grothendieck logos, supplied by \cite[Definition 6.1 and Theorem 11.1]{Sh}.
It is right proper, simplicial, combinatorial and simplicially locally
cartesian closed. Its underlying category is a Grothendieck topos and
its cofibrations are the monomorphisms. In particular every object is
cofibrant. Universal parameter objects below can be nonfibrant.
For any such object $P$, the slice model category $\M/P$ still
presents the derived slice. Over a fibrant base this follows by
taking fibers of mapping Kan fibrations. Base change along a
fibrant replacement of $P$ is a Quillen equivalence by right
properness. For $g:\Gamma\to P$ choose fibrant replacements and
extend the composite $\Gamma\to P\to\widehat P$ across
$\Gamma\into\widehat\Gamma$. The resulting square commutes, so
the pullback functors on slices agree up to canonical isomorphism
around it. All are right Quillen. Thus pulling back a fibration
along $g$ computes derived pullback even for these bases.

We use the local universes construction \cite{LS,LW}. Contexts are
fibrant objects. A type over $\Gamma$ has a code and a name
\begin{equation}\label{eq:code}
                (V,\ E_V\twoheadrightarrow V,\ a:\Gamma\to V)
\end{equation}
with the displayed map a fibration. Its comprehension is the chosen
pullback $a^*E_V$, and its terms are sections, equivalently lifts of
$a$ to $E_V$. A substitution $\sigma$ acts by $a\mapsto a\sigma$
and by precomposition on lifts. Fix pullbacks once for each triple,
using the given fibration itself for an identity name.
The maps between them over substitutions commute with both projections
and therefore compose strictly by uniqueness. This gives the strict
pairing and projection equations. For fixed $\Gamma$ take as enriched
maps between named types all maps between their realized fibrations
in $\M/\Gamma$. Reindex by the canonical pullback identifications.
The equalities for these maps follow from the same projection
identities, also with a simplicial tensor parameter. Every fibration
has a name using its base and the identity. Thus the mapping spaces
and categories of families present the whole derived slice.

For $E$ as in Lemma~\ref{lem:envelope} retain contexts and evaluated
total objects in the essential image of $E$, with all maps between
them. This condition is stable under the pullbacks and small colimits used below.
Codes and universal parameters may still be taken in the ambient
model. In particular an admissible type over $\Gamma$ is a
specific triple \eqref{eq:code} whose evaluated total object belongs
to that image. The code itself is not subject to this condition.
Every arrow in the image over $\Gamma$ has a display representative.
Represent the arrow by an actual map of fibrant objects and factor
it as a trivial cofibration followed by a fibration. The intermediate
object still lies in the image, and the fibration has its identity
name. Thus the restricted family category presents $E_{/\Gamma}$.
In this argument and below the ambient model is taken relative to
$\V$ when we use Lemma~\ref{lem:envelope}. We make choices over
its full collection of codes in an auxiliary universe.

Fix a small simplicial shape $K$ and put $\A=\mathfrak C[K]$, the
simplicial category freely associated to $K$ by coherent realization.
A coherent $K$-diagram of named types is an enriched diagram
$\A\to(\M/\Gamma)_{\mathrm{fib}}$ with a code and name at every
vertex realizing its value. This
is precisely a $K$-diagram in the coherent nerve of the simplicial
category of named types. The simplicial hom objects of $\A$ encode the coherence data.

In the rest of this section $P$ denotes a parameter object.

\begin{lemma}[Parameters for diagrams]\label{lem:paramsplit}
For fixed vertex codes and $K$, the data of names and an enriched
diagram on their realizations in the ambient slice over $\Gamma$
are represented by maps $\Gamma\to P$ for an object $P$ of $\M$.
The bijection is strictly natural under split substitution. With
the codes of both rows fixed, a parameter object also represents
coherent transformations, including the simplices between the rows. This holds
over a possibly nonfibrant $\Gamma$. For the restricted
model, take the maps for which the evaluated inputs are admissible.
\end{lemma}
\begin{proof}
Start from $P_0=\prod_{i\in\operatorname{Ob}\A}V_i$ over which
the pulled back fibrations are $D_i$. For an object $Z\to P_0$
write $Z_B$ for its pullback to $B\to P_0$. The slice exponential
\[
       T_{ij}=(D_j)^{\A(i,j)\otimes D_i}\quad\text{in }\M/P_0
\]
satisfies the ordinary representing formula
\[
 \operatorname{Hom}_{/P_0}(B,T_{ij})
  \cong
 \operatorname{Hom}_{/B}\bigl(\A(i,j)\otimes(D_i)_B,(D_j)_B\bigr).
\]
Here the tensor is the one in the slice. The formula uses preservation
of tensors by pullback, since pullback admits an enriched right
adjoint \cite[Definition 6.1]{Sh}.
In the product of the $T_{ij}$ over $P_0$ impose the unit and
composition equations by equalizers. For the latter compare the
two universal evaluations with source
$(\A(j,k)\times\A(i,j))\otimes D_i$ after pullback, transposing
back into an exponential. This gives $P$.
For transformations apply this construction to
$\mathfrak C[K\times\Delta^1]$ with the specified codes at its
vertices. Restriction to either row gives a map to its parameter
object by representability. All products and equalizers are indexed by sets in the
ambient universe.

The representing bijection uses ordinary maps and equations, with
no localization of the parameter object. In evaluating a point
$\Gamma\to P$ use the unique isomorphisms from iterated pullbacks
to the chosen pullbacks for the individual names. These commute
with both projections, as do their composites for two substitutions.
Consequently the classifying map after substitution along $\sigma$
is exactly the composite with $\sigma$. This applies to the arrow
data as well as to the names. In particular, imposing admissibility
on actual inputs requires no representing object for that condition.
\end{proof}

\subsection{Coherent cocones and the stability argument}

Let $D$ be the universal diagram over $P$ and set
\[
 W_K(i)=\mathfrak C[K^\tri](i,*),\quad
 H=W_K\star D=\int^{i\in\A}W_K(i)\otimes D_i .
\]
The right $\A$-module $W_K$ records the coherent simplices ending at
the vertex $*$. Coherent realization of the cone restricts
to $\A$ on its old objects. There are no arrows from $*$ to the old
objects, and its endomorphism space is the point. Thus an extension
of $D$ with value $Z$ at the apex is a module map from $W_K$ to
$\Map_{/P}(D_{-},Z)$, equivalently a map from the coend $H$ to $Z$.
This is the cone weight of \cite[Section 6]{RV}. Choose a factorization
\begin{equation}\label{eq:factor}
               H\ \xrightarrow[\ \sim\ ]{\,j\,}\ L
                 \ \twoheadrightarrow\ P ,
       \qquad j\text{ a monomorphism}.
\end{equation}

\begin{lemma}[Stability of the chosen constructor]\label{lem:stable}
For every $g:\Gamma\to P$, including maps from nonfibrant objects,
$g^*j$ is a trivial cofibration. Its target exhibits the colimit of
$g^*D$ in the derived slice.
\end{lemma}
\begin{proof}
The fibrant objects over $P$ form a Kan-enriched category since
every object is cofibrant. For fibrant $Z$ over $P$, the simplicial
model axiom gives a trivial
Kan fibration
\[
 \Map_{/P}(L,Z)\longrightarrow\Map_{/P}(H,Z)
 \cong\operatorname{Nat}_{\sSet}
       (W_K,\Map_{/P}(D_{-},Z)),
\]
where the right hand side is the simplicial set of enriched
natural transformations of right modules. The coherent cone weight
criterion \cite[arXiv version, dual of Theorem 6.1.4]{RV} shows that this cocone is
colimiting in the coherent nerve. Pullback commutes with tensors and
colimits, hence $g^*H\cong W_K\star(g^*D)$. Both $D_i$ and $L$ are
fibrant in the slice. The pulled-back cocone therefore computes the
derived base change, which is colimiting by universality of colimits
in the ambient topos.

It remains to show that the actual map $g^*j$ is a weak equivalence.
In $\M/\Gamma$ choose a new factorization and a lift $u$ in the resulting square.
\[
\begin{tikzcd}
 g^*H \arrow[r,"g^*j"] \arrow[d,hook,"j'"',"\sim"]
    & g^*L \arrow[d,two heads]\\
 L' \arrow[r,two heads] \arrow[ur,dashed,"u"] & \Gamma .
\end{tikzcd}
\]
Here $j'$ is a trivial cofibration. The equality $u j'=g^*j$
gives a strict enriched transformation of cocones, the identity on
$g^*D$ and $u$ at the apex. Indeed it is exactly compatibility
with every simplex of the weight. Precomposing with
$\mathfrak C[K^\tri\times\Delta^1]\to
 \mathfrak C[K^\tri]\times[1]$
gives a map of coherent cocones over the fixed diagram. The source
is colimiting by the weight criterion applied to $j'$ and the
target by derived base change. Hence $u$ is a weak equivalence.
It follows that $g^*j$ is a weak equivalence, and it is monic by
pullback. This argument also covers $K=\varnothing$, when $H$ is
initial in the slice.
\end{proof}

\subsection{Computation on the coherent cocone}

\begin{theorem}[Strict stability in a split model]\label{thm:model}
With the codes \eqref{eq:code}, for every small $K$ there are strictly
substitution-stable operations forming the homotopy colimit of a
coherent $K$-diagram, introducing its full coherent cocone, and
extending a dependent section of that cocone. The computation equation
of the extension is strict on the parameterized constructor map.
For a fixed diagram and motive code the extension is simplicial in
the boundary data. A partial section on a subobject of the universal
boundary object can be prescribed before making this choice.
For any coherent transformation of $K$-diagrams, the two rows extend
to colimit cocones joined by a prism restricting to that transformation.
The target cocone is the chosen one. The source cocone may depend
on the transformation. This construction commutes strictly
with external substitution and gives gluing when the transformation
is cartesian.
\end{theorem}
\begin{proof}
\emph{Formation and introduction.} Use the type with code $(P,L\to P)$ and
name $g$ for the colimit.
Its introduction is $j_g=g^*j$. For $Z=H,L$ write
$c^Z_{g,\sigma}:\sigma^* Z_g\cong Z_{g\sigma}$ for the isomorphism
preserving both pullback projections. Then
\[
 c^L_{g,\sigma}\,\sigma^*j_g=j_{g\sigma}\,c^H_{g,\sigma}.
\]
For successive substitutions the two comparison maps have the
same projections, hence agree. For $H$ the comparison also commutes
with the maps from each tensor in the coend by their universal
property. These are the identifications used in split notation. The parameter lemma makes the name of a reindexed
diagram exactly $g\sigma$. For admissible input over a context
of $E$ the total object of $g^*L$ is equivalent to the ambient
colimit of the total diagram, since the slice creates colimits.
It is therefore in the image of $E$ by Lemma~\ref{lem:envelope}.
Thus admissibility is needed only at the given input.

\emph{Dependent extension.} Let $p_C:C\to L_g$ be a named motive, with $L_g=g^*L$. A coherent
dependent boundary is a map $t:H_g\to C$ above $j_g$, with
$H_g=g^*H$, $j_g=g^*j$. In these terms the extension is
\begin{equation}\label{eq:strictbeta}
 \frac{t:H_g\to C\quad p_Ct=j_g}
      {\operatorname{ind}(t):L_g\to C\quad
        p_C\operatorname{ind}(t)=\id\quad
        \operatorname{ind}(t)j_g=t}.
\end{equation}
By Lemma~\ref{lem:stable} and the simplicial model axiom,
restriction is a trivial Kan fibration
\[
 \Map_{/L_g}(L_g,C)\longrightarrow\Map_{/L_g}(H_g,C).
\]
Its target is the fiber at $j_g$ of
\[
 \Map_{/\Gamma}(H_g,C)\longrightarrow\Map_{/\Gamma}(H_g,L_g).
\]
Since $H_g$ is cofibrant and $p_C$ is a fibration, this is a
homotopy fiber. Replacing $H_g$ by the equivalent colimit $L_g$
identifies the two mapping spaces with limits over $K^\op$ of the
mapping spaces out of the diagram objects. Homotopy fibers commute with these limits. Taking the fiber at the
cocone therefore recovers the compatible local sections, including
all higher data in~\eqref{eq:elim}.

We now construct a single simplicial section of restriction, strictly
natural under substitution. For a fixed motive code $E_C\to V_C$ let
\[
 P_1=\Pi_{L\to P}(L\times V_C\to L).
\]
A map into $P_1$ specifies the diagram and a name for its motive.
Over $P_1$ write $j_1:H_1\to L_1$ for the constructor and take the
pullback $C_1\to L_1$ of the motive code along evaluation. In
$\M/P_1$ form the restriction map
\[
 \rho:\Pi_{L_1\to P_1}C_1\longrightarrow
             \Pi_{H_1\to P_1}j_1^*C_1 .
\]

In fact $\rho$ is a trivial fibration. For a monomorphism
$U\into V$ over $P_1$, use subscripts $U,V$ for base change.
By adjunction the lifting problem for $\rho$ asks for an extension
over $L_V$ from
\[
       H_V\amalg_{H_U}L_U\ \longrightarrow\ L_V
\]
against $C_V\to L_V$. The map into $L_V$ is monic because the two
subobjects intersect in $H_U$ in the underlying topos. The inclusion
of $H_V$ in the union is a pushout of $j_U$. Both $j_U$ and
$j_V$ are trivial cofibrations by Lemma~\ref{lem:stable}.
Two out of three now makes the displayed inclusion a trivial
cofibration as well. This proves the lifting assertion, including
the case of nonfibrant parameter objects.

Write $\rho:A\to B$. Given any subobject $R\into B$ and any
partial section $R\to A$ above it, lift against $R\into B$ with
bottom map $\id_B$. This gives a section extending the prescription.
We fix one such section, taking $R=\varnothing$ if nothing is
prescribed. Applying $\Map_{/P_1}(\Gamma,-)$
and using the enriched dependent product adjunction gives a
simplicial section of the restriction map above. Precomposition
in $\Gamma$ proves
$\operatorname{ind}(t)[\sigma]=\operatorname{ind}(t[\sigma])$
in split notation. Indeed the new motive name is $b\sigma^+$
for $b:L_g\to V_C$ and the induced map
$\sigma^+:L_{g\sigma}\to L_g$. The classification of its boundary
and the lift to $E_C$ both use the same pullback projections.
The section is chosen afresh if the prescription changes.
For a fixed
simplicial inclusion $S\into T$ one can prescribe values on
\[
       (T\otimes H_g)\amalg_{S\otimes H_g}(S\otimes L_g)
                       \longrightarrow T\otimes L_g .
\]
Indeed the exponential comparison of $\rho$ with $S\into T$ in
$\M/P_1$ is a trivial fibration by the simplicial model axiom.
Choose a section and transpose using the same adjunction.
Each such relative operation respects all further simplicial
parameters. Choices for different inclusions are independent.
Equation~\eqref{eq:strictbeta} is an equality in the ambient slice.
The object $H_g$ need not itself be a fibrant context.

\emph{Gluing.}
Put $I=K\times\Delta^1$ and $A=K\times\{1\}$. With both rows of
codes fixed let $P'$ represent the entire $I$-diagram, and let
$\pi:P'\to P_D$ classify the row at $1$. Work in the coherent nerve
$\mathcal N$ of the fibrant objects of $\M/P'$. Write
$\alpha:Y\to D$ for the universal transformation. Its target row has
the prescribed colimit cocone with apex $L_1'=\pi^*L_D$.

We first extend this cocone across the prism without changing its
apex. The inclusion $A\into I$ is right anodyne by the dual of
\cite[Corollary 2.1.2.7]{HTT}. Taking its join with
$\varnothing\into\Delta^0$ in the sense of
\cite[Lemma 2.1.2.3]{HTT} gives an inner anodyne inclusion
\[
              I\amalg_A A^\tri\ \longrightarrow\ I^\tri .
\]
Choose an extension into $\mathcal N$. Its restriction to the
source row is a cocone $c$ with apex $L_1'$, hence a map
$H_Y\to L_1'$. Factor this map in the ambient slice as
\[
             H_Y\overset{\sim}{\hookrightarrow} G
                            \xrightarrow{\,p\,} L_1',
             \qquad p\text{ a fibration}.
\]
Since $G$ is fibrant over $P'$, Lemma~\ref{lem:stable} applies
to the first arrow with diagram $Y$. It gives a colimit cocone
$\bar Y$ stable under all changes of parameter. This choice of
the source colimit may depend on $\alpha$.

There are now two consecutive maps of cocones. The factorization
gives $\bar Y\to c$ over $\id_Y$ with apex $p$, by the strict
compatibility with the weight used in Lemma~\ref{lem:stable}.
Precomposing the extension on $I^\tri$ with
$K^\tri\times\Delta^1\to I^\tri$ collapsing the apex interval
gives $c\to\bar D$ over $\alpha$ with apex $\id_{L_1'}$.
To compose, prescribe the degeneracy $s_0\alpha$ on $K$ and
$s_1p$ at the apex. The remaining lifting problem into $\mathcal N$
has domain inclusion
\[
  \bigl(K\amalg\{*\}\into K^\tri\bigr)
                  \square(\Lambda^2_1\into\Delta^2).
\]
It is inner anodyne by \cite[Corollary 2.3.2.4]{HTT}.
The long edge of a filler is a prism with base exactly $\alpha$
and apex exactly $p$. We make both choices of fillers over $P'$
once, before substituting any particular family.

For $g:\Gamma\to P'$ the chosen realization of the target colimit
is $L_g=(\pi g)^*L_D$. Use the code $G\to\pi^*L_D$ and the name
\[
       \ell_g:L_g\to\pi^*L_D
\]
determined by the projection to $L_D$ and the composite
$L_g\to\Gamma\xrightarrow{g}P'$. For a substitution $\sigma$ let
$\sigma^+:L_{g\sigma}\to L_g$ be the induced map of comprehensions.
The maps $\ell_g\sigma^+$ and $\ell_{g\sigma}$ have identical
projections to $L_D$ and $P'$, hence are equal. This argument uses
only the universal property of the chosen pullbacks.

As a type over $\Gamma$, the source apex has code
$(P',G\to P')$ and name $g$. As a family over $L_g$, the glued
type has total object $G_g=\ell_g^*G$. The pullback projections
identify this object canonically with $g^*G$, so it is admissible
for admissible inputs. Cartesianness
may first hold after substitution. Whenever it holds, the comparisons
$Y_{g,i}\to D_{g,i}\times_{L_g}G_g$ are equivalences by~\eqref{eq:criterion},
where $Y_g\to D_g$ denotes the evaluated
transformation.

In transporting the prism to the chosen realizations, use the
pullback isomorphisms at each vertex, conjugating all the enriched
mapping data by these isomorphisms. Their projection identities
give exactly the same maps for successive substitutions as for
the composite. On the base $I$ this recovers the input by
Lemma~\ref{lem:paramsplit}. The strictness here concerns changes
of the external context. We have made no choice of colimit prisms
compatible with composition of arbitrary transformations.
\end{proof}

To obtain a $\V$-small split realization of $E$, start with
one fibrant representative of each equivalence class and a terminal
context. Keep all maps between retained contexts. For each arrow
include one display representative as above, and close under
substitution, comprehension, terms and the specified operations on
retained data. In particular keep the total objects and the maps of the chosen
gluing prisms, including all their simplices.
Use the fixed representatives of shapes, at most $\kappa$ in number.
At each stage bound the lists of retained contexts, codes, names
and all their mapping simplices by an infinite $\nu<\lambda$ with
$\nu\geq\kappa$. There are at most $\kappa\cdot\nu^{<\kappa}<\lambda$
inputs. Each new mapping simplicial set is $\V$-small. Regularity
of $\lambda$ therefore bounds the next stage and the final union. After $\kappa$ stages every input has appeared at a bounded
stage. Coherent realization of a small shape is small, since it uses
finite strings and small colimits. Each diagram, transformation
and boundary therefore uses fewer than $\kappa$ vertex names and maps, and the simplicial operators
add only a small set of restrictions. The union retains the full
mapping spaces between contexts and between named types over each
context. The display representatives give essential surjectivity on
every derived slice. It inherits the operations unchanged.

Theorems~\ref{thm:glue}, \ref{thm:index} and~\ref{thm:model} prove
Theorem~\ref{thm:second}.

\section{The computation rule for a pushout}\label{sec:end}

For the span $K=(b\leftarrow a\to c)$ of Section~\ref{sec:intro},
the two outer weights $W_K(b)$ and $W_K(c)$ are points. At $a$ the
direct arrow to the apex and the two composites give three vertices.
The two triangles of $K^\tri$ give the edges
\[
 I_2=N\bigl(\{a,b,*\}\longleftarrow\{a,*\}\longrightarrow\{a,c,*\}\bigr)
\]
where the three subsets are ordered by inclusion. Indeed the two
copies of $\Delta^2$ meet along the edge from $a$ to $*$. Coherent
realization glues their two mapping intervals at the common vertex
for this edge. Precomposition from $b$ and $c$ selects the two
outer vertices. The coend for the diagram $B\leftarrow A\to C$
is therefore
\[
       H=(B\amalg C)\amalg_{A\amalg A}(I_2\otimes A).
\]

For a motive $C'\to L$, a map $H\to C'$ over $j$ gives sections
on $A,B,C$ and lifts of both constructor homotopies, with endpoints
fixed by those sections. After transport, the lifts compare the
middle section with the two restrictions. Eliminating
the middle section and one comparison gives the single path in
the homotopy pullback of Section~\ref{sec:intro}. This equivalence
can identify distinct strict inputs. For instance, take $A=B=C=*$
in simplicial sets and the constant family with fiber the nerve
of a one-object groupoid with nontrivial group $G$. For fixed $g\in G$ the
two edges of $I_2$ can carry $h$ and $gh$ for any $h\in G$. All these
maps give the same composite $(gh)h^{-1}=g$ in the groupoid.
If we insist on using the point as an already fixed pushout, every
map from it to the nerve restricts along $I_2\to *$ to two identity
edges. Even for $g=1$ this loses every choice with $h\ne1$.
The constructor $I_2\into L$ avoids this collapse. Here $I_2$
itself is the outer horn $\Lambda^2_0$, which has no filler for its
identity map. Thus it need not be a context.

In the split model $\operatorname{ind}(t)j_g=t$ fixes the map on
all of $H$ after base change. In the calculus the restriction
of section data along $J(K)\into J(K^\tri)$ likewise retains the middle
term and both comparisons. The output includes the whole section
triangle over the prism. If the input varies along an arrow, the
relative rule of Theorem~\ref{thm:glue} also fixes the prescribed
complete triangles at its ends. Substitution preserves the equation by
Theorem~\ref{thm:subst}.

For the circle, the monodromy $v^{-1}u$ in
Example~\ref{ex:loop} is already a reduction of the boundary.
Computation precedes that reduction. Gluing recovers the family
up to equivalence. The two models agree on slices and section spaces,
without a preferred identification of raw terms or a splitting
natural in every geometric functor.

\end{document}